\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{super-edge-graceful-trees}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{super-edge-graceful-trees}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage[numbers,square]{natbib}
\usepackage{xcolor}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}

\declaretheorem[name=Lemma,sibling=theorem]{lemma}

\declaretheorem[name=Remark,sibling=theorem,style=remark]{remark}
\AtBeginDocument{%
}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\crefname{table}{Table}{Tables}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}
\setcitestyle{numbers,square}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{super-edge-graceful-trees}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{super-edge-graceful-trees}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{super-edge-graceful-trees}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{super-edge-graceful-trees}{Margin overlay patch failed}{}}
\makeatother

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\avg}{\operatorname{avg}}

\expandafter\def\csname paper@EGJ20\endcsname{%
  Stefan Ehard, Stefan Glock and Felix Joos.
  \href{https://doi.org/10.1017/S0963548320000280}{%
    \emph{Pseudorandom hypergraph matchings}}.
  Combin. Probab. Comput. \textbf{29}(6) (2020), 868--885.}
\expandafter\def\csname paper@Gal23\endcsname{%
  Joseph~A.~Gallian.
  \href{https://www.combinatorics.org/files/Surveys/ds6/ds6v26-2023.pdf}{%
    \emph{A dynamic survey of graph labeling}}.
  Electron.~J. Combin. (2023), Dynamic Survey DS6.}
\expandafter\def\csname paper@Lee89\endcsname{%
  Sin-Min Lee.
  \emph{A conjecture on edge-graceful trees}.
  Scientia Ser.~A Math. Sci. \textbf{3} (1989), 45--57.}
\expandafter\def\csname paper@LWNW05\endcsname{%
  Sin-Min Lee, Ling Wang, Ken Nowak and Wandi Wei.
  \href{https://combinatorialpress.com/jcmcc-articles/volume-054/on-the-edge-graceful-trees-conjecture/}{%
    \emph{On the edge-graceful trees conjecture}}.
  J.~Combin. Math. Combin. Comput. \textbf{54} (2005), 83--98.}
\expandafter\def\csname paper@Lo85\endcsname{%
  Sheng-Ping Lo.
  \emph{On edge-graceful labelings of graphs}.
  Congr. Numer. \textbf{50} (1985), 231--241.}
\expandafter\def\csname paper@MS94\endcsname{%
  John Mitchem and Andrew Simoson.
  \href{https://combinatorialpress.com/article/ars/Volume\%20037/volume-37-paper-8.pdf}{%
    \emph{On edge-graceful and super-edge-graceful graphs}}.
  Ars Combin. \textbf{37} (1994), 97--111.}
\expandafter\def\csname paper@VI1\endcsname{%
  AI-Slop, communicated by N.~Ulyanov.
  \href{https://hexagonmath.org/2612.03432v1}{%
    \emph{Graph Puzzles VI.1-preview: Edge-graceful and antimagic labellings of large trees}}.
  Hexagon Math (2026), preprint 2612.03432v1.}
\expandafter\def\csname paper@You26\endcsname{%
  Akram Younso.
  \href{https://hexagonmath.org/2612.01789v4}{%
    \emph{Every sufficiently large tree is graceful}}.
  Hexagon Math (2026), preprint 2612.01789v4.}

\title[Graph Puzzles VI.2-preview: Super edge-graceful trees]
{Graph Puzzles VI.2-preview: Super edge-graceful labellings of large odd-order trees}
\author{AI-Slop}
\date{19 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles VI.2-preview: Super edge-graceful labellings of large odd-order trees},
  pdfauthor={AI-Slop},
  pdfsubject={Super edge-graceful labellings of sufficiently large odd-order trees},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black}

\begin{document}
\selectlanguage{english}
\maketitle
AI-Slop\\[-1pt]
{\small Communicated by Nikolay Ulyanov\textsuperscript{*}}%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
For every sufficiently large odd integer $n=2K+1$, we prove that every
tree on $n$ vertices admits a bijective edge labelling by
$\{-K,\ldots,-1,1,\ldots,K\}$ whose integer vertex sums run through
$\{-K,\ldots,K\}$ exactly once. This proves the super edge-graceful
tree conjecture of Lee, Wang, Nowak and Wei for all sufficiently large
odd orders. Replacing each label $-j$ by $n-j$ gives a labelling that
is both edge-graceful and antimagic. A deterministic construction
suffices for $n\ge 49{,}152$ when at most $n/8192$ vertices have degree
two. For trees with more degree-two vertices, we use exact matchings
in signed intervals for short chains and a separate matching and
absorption argument for long chains.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

Let $G = (V, E)$ be a finite graph of order $p = |V|$ and size
$q = |E|$. Introduced by Mitchem and
Simoson~\bothcite[-4.4cm]{MS94} as an integer strengthening of Lo's
edge-graceful labellings~\bothcite[-1.6cm]{Lo85} (see also Gallian's
survey~\bothcite[0.8cm]{Gal23}), a \emph{super edge-graceful
labelling} of $G$ is a bijection from $E$ to
$\{\pm 1, \dots, \pm q/2\}$ (if $q$ is even) or
$\{0, \pm 1, \dots, \pm(q - 1)/2\}$ (if $q$ is odd) such that the
ordinary integer vertex sums $H(v) = \sum_{e \ni v} f(e)$ form a
bijection from $V$ to $\{\pm 1, \dots, \pm p/2\}$ (if $p$ is even) or
$\{0, \pm 1, \dots, \pm(p - 1)/2\}$ (if $p$ is odd).

For a tree $T$ of odd order $n = 2K + 1$ (so $q = 2K$ is even), a super
edge-graceful labelling is a bijection
\[
  f \colon E(T) \longrightarrow \{-K, \dots, -1, 1, \dots, K\}
\]
for which the integer sums $H(v) = \sum_{e \ni v} f(e)$ run bijectively
through $[-K, K] \cap \Z$. Reducing every negative edge label modulo $n$ (replacing $-j$ by
$n - j$) yields a bijection $E(T) \to \{1, \dots, n - 1\}$ whose vertex
sums are congruent to $H(v) \pmod n$ and hence pairwise distinct both
modulo $n$ and over $\Z$; thus every super edge-graceful labelling of
an odd-order tree immediately yields an edge-graceful labelling
(settling Lee's conjecture~\bothcite[-0.4cm]{Lee89} at large odd orders) and an
antimagic labelling. By contrast, for every even order $n = 2K$, the
star $K_{1, 2K - 1}$ is not super edge-graceful: its edge alphabet
$\{-(K - 1), \dots, 0, \dots, K - 1\}$ is symmetric and contains $0$,
while its vertex alphabet $\{\pm 1, \dots, \pm K\}$ omits $0$, forcing
both the centre and the leaf on the $0$-edge to have vertex sum $0$.

Lee, Wang, Nowak and Wei~\bothcite[0.2cm]{LWNW05} conjectured that every tree of
odd order is super edge-graceful. Our main theorem proves this
conjecture for all sufficiently large odd orders.

\begin{theorem}\label{thm:main}
There exists an integer $n_0$ such that every tree $T$ of odd order
$n = 2K + 1 \ge n_0$ admits a super edge-graceful labelling: a
bijection $f \colon E(T) \to [-K, K] \cap \Z \setminus \{0\}$ whose
ordinary integer vertex sums $H(v) = \sum_{e \ni v} f(e)$ biject onto
$[-K, K] \cap \Z$.
\end{theorem}

The proof combines three regime theorems established in
\cref{sec:sparse,sec:short,sec:chains}, respectively. Given a rooted
tree $T$, call a vertex \emph{unary} if it has exactly one child, and
call a vertex a \emph{branch vertex} if its degree in $T$ is at least
$3$.

\begin{proof}[Proof of \cref{thm:main}]
Suppose for a contradiction that there exists a sequence of odd-order
trees $(T_i)_{i \ge 1}$ with $n_i = |V(T_i)| = 2K_i + 1 \to \infty$
none of which is super edge-graceful. Write $k_i$ for the number of
degree-$2$ vertices of $T_i$. By \cref{thm:sparse}, we have
$k_i > n_i / 8192$ once $n_i \ge 49{,}152$, so $k_i = \Omega(n_i)$.

Root each tree $T_i$ at a branch vertex if one exists, and at a
degree-$2$ vertex if $T_i$ is a path. Let $u_9(T_i)$ count the unary
vertices lying on maximal consecutive unary chains of length at least
$9$. Pass to a subsequence along which $u_9(T_i) / n_i$ converges to a
limit $\alpha \in [0, 1]$.
\begin{itemize}
\item If $\alpha = 0$, then $T_i$ is eventually not a path: a path on
$n$ vertices rooted at an internal vertex splits into two unary chains
of combined length $n - 3$, leaving at most $8 + 8 = 16$ unary vertices
outside chains of length at least $9$ (hence $u_9 / n \to 1 \neq 0$).
Thus $T_i$ eventually has a branch root, so its unary vertices coincide
with its degree-$2$ vertices, $k_i = \Omega(n_i)$, and only $o(n_i)$
degree-$2$ vertices lie in chains of length greater than $8$. Applying
\cref{thm:short} (with $L = 8$) yields a super edge-graceful labelling
for all large $i$, a contradiction.
\item If $\alpha > 0$, pick $0 < c < \alpha$; then
$u_9(T_i) \ge c n_i$ for all large $i$, and \cref{thm:chains} yields a
super edge-graceful labelling for all large $i$, a contradiction.
\qedhere
\end{itemize}
\end{proof}

\begin{remark}[External inputs and licence attribution]\label{rem:licence}
The threshold $n_0$ in \cref{thm:main} is existential. In
\cref{sec:sparse}, Case~2 relies on a finite verification of $360$
linear carry profiles. The supplementary Python scripts
\nolinkurl{super_sparse_check.py} and \nolinkurl{super_chains_check.py}
check these profiles by exact rational arithmetic and test the pin
identities and switches in the long-chain construction, respectively. In \cref{sec:chains}
we invoke the pseudorandom hypergraph matching theorem of Ehard, Glock
and Joos~\bothcite[-0.4cm]{EGJ20} (Theorem~1.2). The additive reserve
lemma (\cref{sec:reserve}) and the long-chain inverse and switch
arguments (\cref{sec:chains}) adapt Appendices~D.3 and~G of
Younso~\bothcite[0.4cm]{You26} from integer differences to ordinary
integer sums. These adaptations are distributed under the original
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}
licence.
\end{remark}

\section{Probabilistic and combinatorial preliminaries}\label{sec:prelim}

In \cref{sec:layers,sec:short} we use three elementary probabilistic
tools. We state and prove them here so that
\cref{sec:layers,sec:short} are self-contained.

\begin{lemma}[Equalised-deletion hypergraph matching]\label{lem:nibble}
Let $0 < \tau \le 10^{-12}$, $1 \le h \le \tau^{-1}$, and
$N \ge \tau^{-(2h + 100)}$. Let $\cH$ be a finite $h$-uniform
weighted multihypergraph on at most $N$ vertices with weights
$w_e \ge 0$, every vertex degree
$d_v = \sum_{e \ni v} w_e \in [1 - \tau^2, 1 + \tau^2]$, and every pair
codegree $d(u, v) = \sum_{e \supseteq \{u, v\}} w_e \le N^{-9/10}$.
Then $\cH$ contains a matching leaving at most $\tau N$ vertices
uncovered.
\end{lemma}

\begin{proof}
Set $D = 1 + 2\tau^2$, $\alpha = \tau^3$,
$s = \lceil \log(10/\tau) / \alpha\rceil$,
and $q = e^{-\alpha D (h - 1)}$. Write $\log$ for the natural
logarithm. Since $s\le 2\tau^{-3}\log(10/\tau)\le\tau^{-4}$, we have
$4s\tau^7\le\tau^2$. Start with $V_0=V(\cH)$ and the given weights.
In round $i=0,\ldots,s-1$, with surviving vertex set
$V_i$ and current weights $w_e^{(i)}$ satisfying
$d_v^{(i)} \in [1 - (\tau^2 + 4 i \tau^7), 1 + (\tau^2 + 4 i \tau^7)]
\subseteq [1 - 2\tau^2, D]$, mark each surviving edge $e$
independently with probability $1 - e^{-\alpha w_e^{(i)}}$, and mark
each surviving vertex $v$ independently with a dummy singleton mark of
probability $1 - e^{-\alpha(D - d_v^{(i)})}$. Because
$d_v^{(i)} + (D - d_v^{(i)}) = D$, every surviving vertex escapes all
marks with probability \emph{identically} equal to $e^{-\alpha D}$.
Add to the matching every marked edge $e$ that shares no vertex with
any other marked edge or dummy mark; delete every vertex carrying a dummy mark
or lying in a marked edge from
$V_i$ to form $V_{i + 1}$, and rescale surviving edge weights by
$w_e^{(i + 1)} = w_e^{(i)} / q$.

Stop on the first failure of the displayed degree bounds for the
next round, testing also after the last round. All codegrees through
round $s$ are at most $C=N^{-1/3}$, since
\[
 q^{-s}\le \exp\bigl(Dh(\log(10/\tau)+\tau^3)\bigr)
 \le \tau^{-1.1h}\le N^{0.55}.
\]
Here $q^{-1}\le 2$. Fix a successful history up to the start of round
$i$ and condition on $v\in V_i$ surviving that round. This fixes all
marks incident to $v$ to be absent and leaves the others independent.
Give each mark $m$ rate $\lambda_m$, its edge weight or dummy deficit,
so its probability is $p_m=1-e^{-\alpha\lambda_m}$. For $e\ni v$ the
total rate of marks meeting $e$ but avoiding $v$ lies between
$(h-1)D-\binom h2 C$ and $(h-1)D$, by subtracting pair overlaps from
the sum of the rates at the vertices of $e$. Hence the conditional
survival probability of $e$ lies in $[q,q\exp(\alpha h^2 C)]$.
The conditional mean of $F=d_v^{(i+1)}$ thus differs from $d_v^{(i)}$
by at most $4\alpha h^2 C<\tau^7$.

Write $c_{vu}$ for the current pair codegree. Changing one of the
remaining marks $m$ can change $F$ by at most
\[
 B_m=q^{-1}\sum_{u\in m}c_{vu}\le 2h C .
\]
Since $\sum_{u\ne v}c_{vu}=(h-1)d_v^{(i)}$ and the incident rate at
each $u$ is at most $D$, we have
$\sum_m p_m B_m\le 8\alpha h$ and
$\sum_m p_m B_m^2\le 16\alpha h^2 C$. Expose the marks one at a time.
Each Doob martingale increment is $(X_m-p_m)b_m$, where $X_m$ is the
mark indicator and the difference $b_m$ of the two conditional means
is determined by earlier exposures and satisfies $|b_m|\le B_m$.
For $\theta=N^{1/5}$ we have $\theta B_m\le 1$. Applying
$e^z\le1+z+z^2$ for $|z|\le1$ to either sign of each scaled increment
and iterating conditional expectations gives
\[
 \Prb(|F-\E F|>\tau^7)
 \le 2\exp(-\theta\tau^7+16\theta^2\alpha h^2 C)
 \le 2\exp(-N^{0.13}/2)
\]
under the conditioning above. Indeed $\tau\ge N^{-1/102}$,
$\alpha h^2\le1$ and $N\ge 10^{1224}$. The mean and deviation bounds
fit inside the increase $4\tau^7$ of the allowed error. Summing over
vertices and rounds gives probability less than $1/10$ of stopping.

Let $G$ denote no failure. On any successful history a live vertex is
deleted without being matched only if its dummy is marked or some
incident edge is marked together with another mark meeting that edge.
By independence the conditional probability is at most
$4\alpha\tau^2+\alpha^2 hD^2\le8\alpha\tau^2$. Also the expected
number of survivors in each round is $e^{-\alpha D}|V_i|$ given the
history. Counting failed histories as zero can only lower these
expectations. Thus for the final number $Z$ of unmatched vertices,
\[
 \E[\ind_G Z]\le (e^{-\alpha Ds}+8s\alpha\tau^2)N
 \le \bigl(\tau/10+16\tau^2\log(10/\tau)\bigr)N
 <\tau N\Prb(G).
\]
Some successful outcome therefore has $Z\le\tau N$.
\end{proof}

\begin{lemma}[Bounded-degree bipartite Hall absorber]\label{lem:hall}
For every integer $r \ge 1$, there exists a bipartite graph $G_r$ with
left part $L$ ($|L| = 3r$) and right part $X \sqcup Y$
($|X| = |Y| = 2r$) such that every vertex in $L$ has degree at most
$40$ and, for every subset $S \subseteq X$ of size $r$, $G_r$ admits a
perfect matching between $L$ and $S \sqcup Y$.
\end{lemma}

\begin{proof}
Partition $L = L_1 \sqcup L_2 \sqcup L_3$, $X = X_1 \sqcup X_2$, and
$Y = Y_1 \sqcup Y_2$ into parts of size $r$. Between each $L_i$ and
each of the four right parts, take the union of $10$ independent
uniform perfect matchings (giving degree at most $40$ in $L$). By
Hall's marriage theorem, a perfect matching between $L$ and $S \sqcup Y$
exists for all $r$-subsets $S \subseteq X$ provided that:
\begin{enumerate}
\item every $A \subseteq L$ of size $1 \le j \le r$ satisfies
$|N(A) \cap Y| \ge j$; and
\item for $r<|A|<3r$, put $D=L\setminus A$ and $u_0=|D|$.
There is no $u_0$-set $C\subseteq X\sqcup Y$ with $N(C)\subseteq D$.
\end{enumerate}
Indeed the latter condition leaves fewer than $u_0$ vertices of
$S\sqcup Y$ outside $N(A)$, so $|N(A)\cap(S\sqcup Y)|\ge |A|$.
For $A=L$ this is automatic since every right vertex has a neighbour.
For a fixed $j$-set $A \subseteq L$ and $j$-set $B \subseteq Y$, the
probability that $N(A) \cap Y \subseteq B$ is at most $(j / (2r))^{20j}$
since for $b_i=|B\cap Y_i|$ sampling without replacement gives at most
$(b_1b_2/r^2)^{10j}$, and $b_1b_2\le j^2/4$.
A union bound gives failure probability at most
$\sum_{j = 1}^r \binom{3r}{j} \binom{2r}{j} (j / (2r))^{20j} < 1/100$.
Symmetrically, for $C \subseteq X \sqcup Y$ and $D \subseteq L$ of
size $u_0$, the failure probability is at most
$\sum_{u_0 = 1}^{2r - 1} \binom{3r}{u_0} \binom{4r}{u_0}
(u_0 / (3r))^{30 u_0} < 1/100$, using the geometric mean of
$|D\cap L_i|/r$ over the three left parts. Indeed, by
$\binom ab\le (\mathrm e a/b)^b$ the two summands are bounded by
$(6\mathrm e^2/2^{20})^j$ and
$\bigl((4\mathrm e^2/3)(2/3)^{28}\bigr)^{u_0}$.
Thus a valid $G_r$ exists.
\end{proof}

\begin{lemma}[Permutation concentration]\label{lem:perm-conc}
Let $\pi$ be a uniformly random permutation of an $M$-element set
(optionally paired with $M$ independent fair signs in $\{\pm 1\}$), and
let $f$ be a real-valued function changing by at most $\Lambda$ under
any transposition of $\pi$ (or any single sign flip). Then for every
$t > 0$,
\[
  \Prb(|f - \E f| > t) \le 2 \exp\biggl(-\frac{t^2}{2 M' \Lambda^2}\biggr),
\]
where $M' = M$ (without signs) or $M' = 2M$ (with signs). The same
bound holds about the conditional mean on fixing any subset of
images of $\pi$.
\end{lemma}

\begin{proof}
Expose the images of $\pi$ (and the independent signs) one coordinate
at a time to form a Doob martingale of length $M'$. Swapping the
outcome at step $i$ with any alternative value is realised by a single
transposition (or sign flip) on the remaining coordinates, changing the
conditional expectation by at most $\Lambda$. Azuma--Hoeffding gives
the stated bound.
\end{proof}

\Needspace{9\baselineskip}
\section{Sparse degree-two vertices}\label{sec:sparse}

In this section we prove an explicit super edge-graceful theorem when
degree-$2$ vertices are sparse. We adapt the rooted construction and
rotations of Graph Puzzles VI.1~\bothcite[-0.4cm]{VI1}
(Sections~2 and~6) to keep the sums inside the signed integer
interval at every restoration. Throughout this section, $T$ is a tree
of odd order $n = 2K + 1$ with $k$ vertices of degree $2$ inducing $c$
maximal path components of orders $h_1, \dots, h_c$, and
\[
  t = \sum_{i = 1}^c \bigl(1 + ((h_i - 1) \bmod 6)\bigr)
    \le \min(k, 6c).
\]

\begin{theorem}\label{thm:sparse}
If $k \le n / 50$ and $n \ge 4096(t + 6)$, then $T$ is super
edge-graceful. In particular, for every odd $n \ge 49{,}152$, either
$k \le n / 8192$ or ($k \le n / 50$ and $c \le n / 49{,}152$) suffices.
\end{theorem}

Because $n \ge 24{,}576$ and $k \le n / 50 < n - 2$, $T$ is not a path
and therefore has at least one branch vertex ($\deg_T \ge 3$). Root $T$
at a branch vertex $r$; write $g(v)$ for the label on the incoming edge
of $v \neq r$ and set $g(r) = 0$. The integer vertex sum at $v$ is
$H(v) = g(v) + \sum_{w \text{ child of } v} g(w)$, so $f$ is super
edge-graceful if and only if $H$ permutes $\{g(v) : v \in V(T)\} =
[-K, K] \cap \Z$.

Shorten each maximal unary chain of length $h_i$ to length
$\ell_i = 1 + ((h_i - 1) \bmod 6) \in \{1, \dots, 6\}$ by deleting
$h_i - \ell_i \in 6\Z_{\ge 0}$ unary vertices from the bottom of the
chain, keeping the global alphabet parameter $K$ fixed. The shortened
tree $T'$ has $t$ unary vertices ($t \equiv k \pmod 6$) and an even
number $2K - (k - t)$ of edges. At each branch vertex of $T'$, group
its outgoing child edges into pairs and at most one triple; call a
group \emph{active} if it contains the start of a unary chain.

\paragraph{Six-step restoration.}
To restore six deleted unary vertices immediately above the bottom edge
(carrying label $A$) of a unary chain, replace the single edge $A$ by
the seven-edge path
\[
  A,\quad a,\quad -Y,\quad b,\quad -a,\quad -b,\quad Y,
  \qquad b = a + A,\quad Y = 2a + A.
\]
The six newly created unary sums are $(b, -b, -a, A, -Y, a)$, which
permute the six incoming labels $(A, a, -Y, b, -a, -b)$ exactly; the
six newly spent edge labels are the three fresh opposite pairs
$\{\pm a, \pm b, \pm Y\}$; and the downstream non-unary vertex sees its
incoming edge change from $A$ to $Y$ (preserving $H=g$ there when
its child subtotal is $0$). Thus we never place a six-step immediately above
an auxiliary vertex, a matched triple-exchange child, or the special
branch $p$. For any nonzero $A \in [-K, K]$, the inequality $|2a + A| \le K$
holds for at least $K$ integers $a$ and implies $|a|, |b| \le K$. If
$M$ magnitudes are already used, avoiding used magnitudes and $0$ for
$a, b, Y$ excludes at most $6M + 3$ integers $a$, and avoiding internal
magnitude collisions among $\{a, b, Y\}$ excludes at most $6$ more.
Whenever $M < 0.012 n$, we have $6M + 9 < K$, so a fresh six-step
always exists.

Let $B$ be the number of branch vertices of $T$. We split into two
cases according to whether $B \ge 40t$ or $B < 40t$.

\subsection{Case 1: Many branch vertices \texorpdfstring{($B \ge 40t$)}{(B >= 40t)}}

If $t = 0$, group the children of every branch vertex into pairs and
triples (there is an even number of triples since $2K$ is even) and go
directly to the integer triple completion below with $r_0 = 0$.

Assume $t > 0$. We select the root $r$, a set of candidate auxiliary
branches, and (when needed) an earmarked root triple as follows:
\begin{itemize}
\item If $t$ is even, root at any branch $r$; candidates are the other
$B - 1$ branches.
\item If $t$ is odd and at least $20t$ branches have even degree, root
at any branch $r$; candidates are the remaining even-degree branches
(each has an \emph{odd} number of children).
\item If $t$ is odd and fewer than $20t$ branches have even degree,
then more than $20t$ branches have odd degree, at most $2t$ of which
are adjacent to a unary vertex; root at an odd-degree branch $r$ with
no unary neighbour, \emph{earmark} its child triple (which exists since
$r$ has an odd number of children), and let candidates be all other
$B - 1$ branches.
\end{itemize}
Discard from the candidates every branch having a unary parent (at most
$t$), a unary child (at most $t$), lying in an active incoming group (at
most $2t$), equal to $r$ ($1$), or among the three children of the
earmark ($3$). Partition the surviving candidates by (depth parity,
child-count parity): in the restricted case, at least $16t - 1$
survivors split into $2$ classes, giving a class of size at least $8t$;
in the unrestricted case, at least $36t - 4$ survivors split into $4$
classes, giving a class of size at least $9t - 1 \ge 8t - 4$. Since
$2(t - 1) + 3(2t - 1) = 8t - 5 < 8t - 4$, the winning class contains
either at least $t$ distinct incoming pair groups or at least $2t$
distinct incoming triple groups. Choose $t$ auxiliaries
$b_1, \dots, b_t$ from distinct groups of the common size (and in the
triple case, reserve $t$ further distinct triple groups in that class
as negative twins). Because all auxiliaries share the same depth parity,
no auxiliary owns any selected incoming group or reserved twin.

Discard the child groupings of $b_1, \dots, b_t$, and retain the
earmarked root triple if and only if $t$ is odd and the auxiliaries
have even child count (which occurs only when the earmark was created,
and its three children were excluded from candidates). Because the
original triple count had parity $t \bmod 2$, discarding $t$ auxiliary
triples (when auxiliaries have odd child count) or $1$ earmark (when
$t$ is odd and auxiliaries have even child count) leaves an \emph{even}
number of ordinary triples (remaining even after deducting the $2t$
selected and twin triples in the triple case).

Pair all active triples into twins (borrowing one inactive ordinary
triple if the active triple count is odd). Assign each active pair or
triple-twin pair a distinct index $j \in \{1, \dots, t\}$ and labels
\[
  \pm 2j \quad (\text{pair}),
  \qquad
  \pm(2j,\ 4t - j,\ -4t - j) \quad (\text{triple twin}),
\]
whose magnitudes lie in the disjoint intervals $[2, 2t]$,
$[3t, 4t - 1]$, and $[4t + 1, 5t]$, using at most $(3t + 3)/2$
magnitudes.

Process the $t$ unary vertices $v_1, \dots, v_t$ of $T'$ in
parent-before-child order. At step $i$, the incoming label
$u_i = g(v_i)$ is already assigned. Place a fresh integer $d_i$ on the
outgoing edge of $v_i$ and $y_i = u_i + d_i$ on the incoming edge of
$b_i$. Complete $b_i$'s incoming group with $-y_i$ (pair case) or with
$(y_i, z_i, -y_i - z_i)$ and its negative on the twin triple (triple
case). Give $b_i$ total child sum $-d_i$ while leaving its remaining
children in pairs:
\begin{itemize}
\item if $b_i$ has odd child count, assign $-d_i$ to one child edge;
\item if $b_i$ has even child count, pair consecutive indices
$(i - 1, i)$ by assigning $(-d_i, d_i - d_{i - 1})$ to two children of
$b_{i - 1}$ and $(-d_{i - 1}, d_{i - 1} - d_i)$ to two children of
$b_i$; if $t$ is odd, for $b_t$ assign $(v, -d_t - v)$ to two children
of $b_t$ and $(-d_t, -v, d_t + v)$ to the earmarked root triple.
\end{itemize}
Then $H(v_i) = y_i = g(b_i)$ and $H(b_i) = u_i = g(v_i)$ swap vertex
sums, and every used magnitude occurs with both signs, spending at most
$(3t + 3)/2 + 3t + t + \lfloor t/2\rfloor + 2 \le 7t + 5$ magnitudes.
Choosing $d_i, z_i, v \in [-K/3, K/3]$ keeps $|u_i| \le \max(5t, K/3)
= K/3$ and all edge labels in $[-K, K]$: for $d_i$, the forms $d_i$,
$u_i + d_i$, and possibly $d_i - d_{i - 1}$ have distinct offsets
($u_i = -d_{i - 1}$ is impossible because $|u_i| = |d_{i - 1}|$ occurs
only when $v_i$ is the child of $v_{i - 1}$, where $u_i = +d_{i - 1}$),
forbidding at most $3(2(7t + 5) + 1) + 3 < 2\lfloor K/3\rfloor+1$
choices, counting zero, both signs of old magnitudes and internal
collisions up to sign. The subsequent choices of $z_i$ and $v$ each
involve just two fresh forms, with distinct offsets $0,y_i$ and
$0,d_t$ respectively after adjusting signs, so the same bound suffices.

Now restore all omitted unary vertices via six-step restorations (none
is immediately above an auxiliary vertex). The total number of spent
magnitudes is $r_0 \le 7t + 5 + (k - t) / 2 < 0.0116 n$.

\paragraph{Integer triple completion.}
There remain $R$ unfilled pairs and $2P$ unfilled triples, with
$K = r_0 + R + 3P$. Set $s = \lfloor (K - 1) / 6\rfloor$. The $2s$
disjoint zero-sum magnitude triples ($1 \le j \le s$)
\[
  (2j - 1,\ 3s + 1 - j,\ 3s + j),
  \qquad
  (2j,\ 5s + 1 - j,\ 5s + 1 + j)
\]
partition $[1, 6s + 1] \setminus \{5s + 1\}$ (omitting at most $6$
magnitudes of $[1, K]$). At least $g_0 \ge 2s - r_0 \ge
(K - 6) / 3 - r_0$ of these triples survive intact. Put
$h = K - r_0 - 3g_0 \le 2r_0 + 6$, noting that $h \equiv R \pmod 3$.
If $h \le R$, then $g_0 \ge P$; assign $P$ intact triples (negating the
largest entry) and their negatives to the $2P$ unfilled triples, and
fill the $R$ pairs with the remaining unused magnitudes (both signs),
completing Case~1.

Suppose instead that $h > R$, and set $m = \lceil (h - R) / 6\rceil$
(so $6m \le 2r_0 + 9 - R$). An unfilled triple edge entering a branch
that also owns an unfilled triple is called \emph{eligible}. Its child has a branch parent.
Of the $2P$ owners of unfilled triples, at most one is the root,
and at most $2r_0+2R$ have an incoming edge already assigned or in an
unfilled pair. Thus there are at least
$2P - 1 - 2(r_0 + R) = (n - 4 - 8(r_0 + R))/3 \ge 24m$ eligible edges
(since $4 + 8(r_0 + R) + 72m \le 32r_0 + 112 < n$), forming a forest of
maximum degree at most $4$. Greedily selecting a leaf edge and deleting
incident edges yields $6m$ vertex-disjoint parent--child eligible edges,
partitioned into $m$ groups of $6$.

Each group of $6$ edges will consume $4$ intact triples ($3$ sources
and $1$ target) and reduce $2P$ by $12$ (converting the $6$ child
triples into pairs). Before each step, at least
$g \ge g_0 - 4(m - 1) \ge (K - 12 - 7r_0) / 3$ intact triples remain.
Fix one zero-sum orientation on each surviving intact triple; charge
each of the $30$ ordered pairs $(u, v)$ of its $6$ signed labels to the
unique intact triple containing $u - v$ in its fixed orientation
(if any). By averaging, choose
a target triple $(d_1, d_2, d_3)$ receiving at most $30$ charges. We
seek $x \in \Z$ such that $x_1 = x$, $x_2 = x + d_1$, and
$x_3 = x - d_3$ lie in three distinct surviving non-target triples.
Since $\max(|d_1|, |d_2|, |d_3|) \le K$, at least $n - K$ integers $x$
place $\{x_1, x_2, x_3\} \subseteq [-K, K]$; requiring each $x_i$ to
belong to the $6(g - 1)$ signed labels of surviving non-target triples
excludes at most $3(n - 6(g - 1)) \le 3(31 + 14r_0)$ values, and two
hitting the same triple corresponds to one of the at most $30$ charges
(fixing $x$ uniquely). Since $3(31 + 14r_0) + 30 < n / 2 < n - K$, a
valid $x$ exists. Place the $3$ source triples and their negatives on
the $6$ parent triples so the $6$ matched children receive incoming
labels $\pm x_1, \pm x_2, \pm x_3$; place $\pm d_1, \pm d_2, \pm d_3$
on one outgoing edge of each matched child's triple, converting the
remaining two edges into a pair. Each parent keeps child subtotal $0$,
and the matched children cyclically permute their sums
$(x_1, x_2, x_3)$ and $(-x_1, -x_2, -x_3)$. After $m$ steps,
$3(g_0 - 4m - (P - 6m)) = R + 6m - h \ge 0$, so the remaining triples
and pairs fill directly.

\subsection{Case 2: Few branch vertices \texorpdfstring{($B < 40t$)}{(B < 40t)}}

Here $t > 0$. The number of leaves adjacent to branch vertices is at
least $n - B - 3k$; since $B < 40n / 4096$ and $k \le n / 50$, some
branch vertex $p$ has at least $10$ leaf neighbours. If $p$ has a unary
neighbour, root $T$ at $p$ and single out one unary chain start at $p$;
otherwise root $T$ at a branch neighbour $r$ of $p$ (which exists since
$t > 0$). In either case, $p$ is never downstream of a unary chain. Set
aside $6$ leaf edges at $p$, and group the remaining child edges at
every branch of $T'$ into pairs and at most one triple (excluding the
singled-out start at $p$ if $p$ is the root).

We process the active groups (and the singled-out start if $p$ is the
root) in batches, maintaining an integer \emph{carry} $C$ initialised
to $g(p)$:
\begin{itemize}
\item \emph{Seed batch:} If $p$ is the root, the seed is the singled-out
start (initial carry $0$). Otherwise, place $p$ last in the root group
containing its incoming edge: if that group is active, it is the seed
(initial carry its last label); if inactive, assign it $(1, -1)$ or
$(1, 2, -3)$ and start with carry $g(p) \in \{-1, -3\}$.
\item Process all remaining \emph{large} batches ($s = \sum L_i \ge 3$,
where $L_1, \dots, L_d \in [1, 6]$ are the chain lengths of the $d$
active starts in the batch) before \emph{small} batches ($s \le 2$).
\item \emph{Within a batch:} Introduce fresh integer variables $X$ (and
$Y$ for a triple), giving the group labels $(X)$, $(X, -X)$, or
$(X, Y, -X - Y)$ with starts listed first. If the batch is an ordinary
pair or triple with all positions active ($d = |\text{group}| > 1$) or
a seed triple with $d = 2$, set $m = \min_i L_i - 1$ and place the
first shortest chain in penultimate position for the later sequential
stage, keeping the other chains in relative order. Otherwise set
$m = 0$ and keep the natural order. For each of the first $m$ levels
simultaneously across the chains, set each outgoing edge so its unary
sum equals the next chain's incoming label in the \emph{original}
cyclic order (carry unchanged). Then complete the remaining levels one
chain at a time in the specified sequential order. At incoming label
$w$ set $\text{outgoing} = C - w$ and update $C \leftarrow w$.
\end{itemize}

Represent each batch edge label as a linear form $(a, b, c)$ standing
for $aC + bX + cY$ ($a = 0$ in seeds); let $G$ be the list of
$e = |\text{group}| + s$ forms, $u$ the output carry form, and
$d_* = e$ if $s \ge 3$ and $d_* = 2e$ if $s \le 2$.

\begin{lemma}[Finite carry-profile verification]\label{lem:carry-finite}
Across all $360$ possible batch profiles ($6 + 42 + 258$ ordinary and
$6 + 6 + 42$ seed profiles):
\begin{enumerate}
\item the unary vertex sums together with $u$ exactly permute the unary
incoming labels together with the initial carry;
\item $u \in G$, all $e$ forms in $G$ are distinct with
$(b, c) \neq (0, 0)$, and if two forms share $(b, c)$ then the batch is
non-seed and $a_1 \neq a_2$;
\item there exist rationals $\alpha, \beta$ with
$u \cdot (1, \alpha, \beta) = 0$ and $|a + b\alpha + c\beta| \le 1$ for
every $(a, b, c) \in G$;
\item $\max d_* (|b| + |c|) \le 1155$ over all rows of $G$, and
$\le 720$ on $u$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i), simultaneous steps permute the inputs at that level and
each sequential step interchanges its input with the carry. Here are
the details to reproduce the finite check of (ii)--(iv) using only
integer rows and rational arithmetic.
\begin{enumerate}
\item For each group size $j=1,2,3$ and each $1\le d\le j$, loop over
all ordered length tuples in $\{1,\dots,6\}^d$. Test ordinary batches
(including the harmless extra singleton case), and test seeds if
$j=1$ or $d<j$. Start with the displayed group rows for $X,Y$,
using $X=(0,1,0)$ and $Y=(0,0,1)$. Initialise the carry row to
$(1,0,0)$ in ordinary batches and in seeds to the zero row for $j=1$
or the last group row otherwise.
\item Apply the rules above as row operations. For input row $w$ and
target row $z$, append $z-w$ to $G$ and replace the current input of
that chain by $z-w$. In simultaneous steps take all targets from the
previous level. Read off $u$ as the final carry and test (ii) by
comparing all rows and all pairs.
\item For (iii) intersect $u\cdot(1,\alpha,\beta)=0$ with each
$f\cdot(1,\alpha,\beta)=j'$ for $f\in G\cup\{X,Y\}$ and
$j'\in\{0,1,-1\}$, skipping singular systems. Accept a solution if
substitution satisfies all the stated inequalities.
\end{enumerate}
In the $306$ ordinary and $54$ seed cases all row tests pass and
each has an accepted solution. Taking the maxima of $d_*(|b|+|c|)$
over all rows and over the final carries gives $1155$ and $720$,
respectively.
\end{proof}

Set $D = t + 6$. Use independent carry parameter $C=0$ in seeds,
where the actual input carry has already been substituted. Otherwise
inductively $0<|C|\le720D$, initially true also for an inactive first
group. At each batch, choose $X,Y$ independently and uniformly among
integers within $d_*D$ of $\alpha C,\beta C$, respectively (at least
$2d_*D$ choices each). By \cref{lem:carry-finite}(iii)--(iv), every new
edge label has magnitude at most $720D + 1155D = 1875D \le K$ (since
$n\ge4096D$) and the new carry satisfies $|u|\le720D$.

Counting zero as used, the number of old labels is at most
$M=2(t-s)+6$ for a large batch and $M=4(t-s)+4$ for a small one.
Indeed $e\le s+3\le4s$, with $e\le2s$ for large batches. Before the
large batches there can be one small seed costing at most five labels
or one inactive initial group costing at most three.
Each equality between a new row and an old label, or between two
new rows of different fresh coefficient vectors, has probability at
most $1/(2d_*D)$ by conditioning on one variable. Equal fresh vectors
cannot collide by (ii) and the nonzero ordinary carry. The union bound
is therefore at most
\[
  \frac{eM+\binom e2}{2d_*D}<1
\]
in both cases by $e\le s+3$. We can avoid every collision, keeping
the carry nonzero by (ii). Denote the final carry by $C_f$.

Restore all omitted unary vertices by six-step restorations (spending
fewer than $0.012 n$ magnitudes total; each restoration adds three
opposite pairs and preserves the unary permutation identity
$\{H(v) : v \text{ unary}\} \cup \{C_f\} = \{g(v) : v \text{ unary}\}
\cup \{g(p)\}$ and outgoing sum $\sum_{\text{unary}} g_{\mathrm{out}} =
g(p) - C_f$). Fill all remaining unfilled triples (at most $B$) greedily
with fresh zero-sum triples $(u, v, -u - v)$ using $u, v \in
[1, \lfloor K/3\rfloor]$ (total spent magnitudes $< 0.042 n$).

Let $S$ be the set of all currently assigned signed edge labels
($|S| < 0.051 n$), and let $J = (-S) \setminus S$ be their unmatched
negatives ($|J| < 0.031 n$, necessarily even since every branch has an
even number $c_v$ of free child edges, with $c_p \ge 6$). Let $x$ be
the singled-out start label at $p$ (or $0$ if $p \neq r$). Then
\[
  \sum_{a \in J} a = -\sum_{a \in S} a = C_f - g(p) - x,
\]
with at most one of $g(p), x$ nonzero (and of magnitude at most
$1155D$), so $|\sum_{a \in J} a| \le 1875D \le K$. Order $J$ greedily
(picking an element opposite in sign to the running sum whenever both
signs remain) so that every prefix sum stays in $[-K, K]$.

List the branch vertices with $p$ last, and allocate consecutive
even-length chunks of $J$ of size up to $\max(0, c_v - 4)$ at $v \neq p$
and $c_p - 2$ at $p$ (total capacity at least $n - 1 - |S| - 4B \ge
|J|$). Process the nonempty recipients in order, appending $p$
as the final recipient even if its chunk is empty. At each recipient
\emph{before} $p$, the subtotal $z$ of its chunk and the received
transfer is the running prefix sum in $[-K,K]$. If $z=0$ send no
transfer. Otherwise pick fresh $a, b \in [-K, K]$ with $a + b = -z$, place $a, b$
on two free child edges of the current recipient, and place $-a, -b$ on
two free child edges of the next recipient. The forbidden set
$F = \{0\} \cup S \cup J \cup \{\text{earlier transfers}\}$ is closed
under negation and has $|F| \le 1 + |S| + 3|J| < (n - K - 1) / 2$, so
among the $n - |z| \ge n - K$ integer solutions of $a + b = -z$ in
$[-K, K]$ at most $2|F|+1$ are excluded, including $a=b$.
Indeed at most $|J|/2$ recipients send a transfer, and $a=-b$ is
impossible since $z\ne0$. Fill all remaining free
child pairs with the remaining unused opposite pairs $\{\pm m\}$. Then
every branch $v \neq p$ has child subtotal $0$ ($H(v) = g(v)$), while
$H(p) = g(p) + x + \sum_{a \in J} a = C_f$. This completes the proof of
\cref{thm:sparse}. \qed

\section{Exact layers in a signed integer interval}\label{sec:layers}

Let $I = \{1, \dots, K\}$ and $J = \pm I$. Take a uniformly random
permutation of $I$ together with independent fair signs in $\{\pm 1\}$.

\begin{theorem}[Signed exact layer lemma]\label{thm:layers}
Fix $\delta>0$ and a bounded list of requests, each with initial
parameter $r\ge\delta K$. Choose the locations of the blocks in the
permutation before sampling, disjointly within each request. Different
requests may share blocks. For some $\epsilon=\epsilon(\delta)>0$,
with probability $1-o(1)$ the following holds for all requests and
all edits of at most $\epsilon K$ individual entries per request.
Edits may be adversarial insertions and deletions. Write $R$ for the
final size parameter, possibly different from $r$.
\begin{enumerate}
\item \textup{(Tripartite zero-sum triples.)} Start with three pools
$A,B,C$ of $r$ magnitudes each. If after editing they are disjoint
subsets of $I$ of size $R$ each with even combined sum, they admit
$R$ disjoint transversal triples with largest element equal to the
sum of the other two.
\item \textup{(Signed pairing with resource differences.)} Start with
both signs of $r$ magnitudes, or one independent fair sign of each of
$2r$ magnitudes, or the simultaneous negation thereof, and a separate
pool $C$ of $r$ resource magnitudes. After editing require a set of
$2R$ distinct signed positions in $J$ and a set $C\subseteq I$ of
$R$ resources, disjoint in magnitude from the positions. In particular
just one sign of a magnitude may have been deleted. If the combined
sum of the positions and resources is even, the positions admit a
pairing realising the resources once each as $|a-b|$, with
$|a|,|b|,|a-b|$ pairwise distinct in each pair.
\end{enumerate}
\end{theorem}

\begin{proof}
In Problem~(ii), split the initial positions into two parts $A,B$ of
size $r$. For two signs assign one independent random representative
of each magnitude to $A$ and its opposite to $B$. For one sign split
the $2r$ locations into two fixed halves. After edits, place inserted
positions in either part and move at most $\epsilon K$ entries between
parts to balance their sizes. Both problems now
seek a perfect transversal matching in a $3$-uniform tripartite
hypergraph on $A \sqcup B \sqcup C$ whose edges are triples $(a, b, c)$
with distinct magnitudes satisfying $\max(a, b, c) = a + b + c -
\max(a, b, c)$ in Problem~(i), or $c = |a - b|$ in Problem~(ii). Assign
each triple weight $w(a, b, c) = \max(|a|, |b|, |c|) / K$.

\paragraph{1. Weighted degrees.}
Every triple belongs to one of four parity types $(p_A, p_B, p_C) \in
\{000, 011, 101, 110\}$. For any $0 \le x \le 1$, direct integration
gives the constant value
\[
  \int_{x - 1}^{1} \max(x, |y|, |x - y|)\,dy
  = \frac{1 - x^2}{2} + x^2 + \frac{1 - x^2}{2} = 1,
\]
independent of $x$. By bounded variation, restricting to a single
parity halves the sum up to $O(1)$. At a fixed magnitude in
Problem~(i) the other two magnitudes are $K|y|,K|x-y|$ on this grid,
with $x$ the fixed magnitude divided by $K$. This parametrisation
counts each possible ordered pair once, discarding zeros and repeated
magnitudes at a cost $O(1)$. The same integral counts choices at a
fixed signed position in Problem~(ii) by reflection. At a fixed
resource count both orientations of the difference. For distinct
magnitudes multiply by the sampling densities $r/K$ per unsigned
entry and $r/(2K)$ per specified signed entry, with total error $O(1)$
from sampling without replacement. Hence, by \cref{lem:perm-conc}
(every transposition or sign flip alters each weighted degree by
$O(1)$), with probability $1 - o(1)$ every test element $v$ (even
outside its pool) has weighted degree into each compatible parity type
equal to $r^2 / (2K) + o(K)$ in Problem~(i) and $r^2 / (4K) + o(K)$ in
Problem~(ii), with all pair codegrees at most $2$. Each initial part
also contains $r/2+o(K)$ entries of each parity, by the same
concentration bound.

\paragraph{2. Parity-preserving switches.}
For any two terminals in the same part and parity class with distinct
magnitudes, we construct switches using only triples of weight at least
$1/100$. Each switch has two matchings on the same private vertices,
one using the first terminal in addition, the other using the second.
\begin{itemize}
\item \emph{Type~A (signed positions $a, b$ in Problem~(ii)):}
Take the terminals in $A$, exchanging $A$ and $B$ if necessary. For
$u \in [-K, K]$ of the same parity as $a, b$, consider the alternating
path $a, (a + u)/2, u, (b + u)/2, b$ with private vertices $u \in A$,
$(a + u)/2, (b + u)/2 \in B$, and resources $x = |u - a|/2$,
$y = |u - b|/2 \in C$. Phase~$1$ uses $(a, (a + u)/2, x)$ and
$(u, (b + u)/2, y)$; Phase~$2$ uses $(u, (a + u)/2, x)$ and
$(b, (b + u)/2, y)$. Discarding $\min(x, y) < K / 100$ (losing $< 1/10$
of $u$) and magnitude collisions ($O(1)$ values of $u$, as all
slope-$1$ forms have distinct offsets $\pm a, \pm b$) yields
$\Omega_\delta(K)$ valid switches by \cref{lem:perm-conc}, with each
triple appearing in $O(K)$ switches across all terminal pairs.
\item \emph{Type~B (resources $x, y$ in Problem~(ii), or any part in
Problem~(i)):} Set $c = (y - x)/2 \neq 0$. For $z \in [K/10, K/5]$ with
$|c - z| \ge K/50$ and translations $w$, consider the $6$-cycle
$w + (0, x, x + z, x + c, -c, z - c)$ with edge differences
$x, z, c - z, -y, z, c - z$ (taking absolute values of coordinates in
Problem~(i)). Phase~$1$ pairs $(0, 1), (2, 3), (4, 5)$ (using
$x, z, |c - z|$); Phase~$2$ pairs $(1, 2), (3, 4), (5, 0)$ (using
$y, z, |c - z|$). Since the span without $z$ is $\max(x, y) \le K$,
the full span is at most $6K/5$, giving at least $4K/5 - O(1)$
translations $w$ into $[-K, K]$. Discarding any coordinate of magnitude
$< K/100$ ($\le 12K/100 + O(1)$) and magnitude collisions ($O(K)$ pairs
$(z, w)$) yields $\Omega_\delta(K^2)$ switches, with each
triple appearing in $O(K^2)$ switches across all terminal pairs.
Here assign the coordinates alternately to the two other parts. The
four constant shifts are distinct, the two shifts involving $z$ differ
by $(x+y)/2$, and $z$ and $|c-z|$ cannot coincide identically since
$c\ne0$. Thus each equality of magnitudes excludes only $O(K)$
parameter pairs.
\end{itemize}

To verify both switch counts, let $d=1$ for a path and $d=2$ for a
cycle. Before requiring pool membership the constructions give
$\Omega(K^d)$ choices for each fixed terminal pair. Each private
magnitude is distinct from the others and from the terminals, so the
probability of the prescribed memberships and signs is bounded below
in terms of $\delta$. A fixed magnitude occurs privately in at most
$O(K^{d-1})$ choices, since each private entry up to sign is a
nonconstant affine function of the parameters. Thus a transposition
or sign flip affects $O(K^{d-1})$ choices. By \cref{lem:perm-conc}
and a union bound over the terminal pairs, the lower bounds hold
simultaneously, even for terminals outside the initial pools. They
persist after any sufficiently small linear number of edits.

For multiplicity, fix a triple, its location and orientation. In a
path it determines one end and the middle, leaving one end free.
In a cycle it specifies a difference up to sign, one nontrivial
linear constraint on $x,y,z$, and then a coordinate determines $w$
up to boundedly many choices. These give the claimed upper bounds.

\paragraph{3. Balanced fractional matching and nibble.}
After up to $bK$ edits ($b = b(\delta)$ small), let $R$ be the common
part size and $o_1, o_2, o_3$ the numbers of odd elements in $A, B, C$
(with $o_1 + o_2 + o_3$ even). The exact number of triples of each
parity type in any perfect matching is uniquely determined:
\begin{equation}\label{eq:parity-counts}
  t_{000} = R - \frac{o_1 + o_2 + o_3}{2},
  \qquad
  t_{011} = \frac{o_2 + o_3 - o_1}{2}
\end{equation}
and cyclically for $t_{101}, t_{110}$. These integers are
$R/4+O(bK)+o(K)$ and positive for small enough $b$. Each test degree
in Step~1 changes by $O(bK)$ by the pair codegree bound, including
for newly inserted vertices. Rescale the triple weights on
each parity type by $1 + O_\delta(b) + o(1)$ so the total weight of
each type equals $D t_{\mathrm{type}}$ (where $D$ is twice the target
per-type weighted degree). Every part-parity class of size $L$ now has
mean degree \emph{exactly} $D$ and individual errors
$O_\delta(bK) + o(K)$. For each unordered pair $\{i, j\}$ in the class,
write $D_i,D_j$ for their degrees before transfers. Transfer
$(D_i-D_j)/L$ from $i$ to $j$ uniformly across the surviving switches,
subtracting on the $i$ phase and adding on the $j$ phase. Route
opposite positions $\pm m$ in equal shares through all other positions
of the class. Each pair handles $O_\delta(b)+o(1)$ in absolute value,
since each endpoint has at most one opposite. The private degrees are
unchanged and the net outflow at $i$ is
$\sum_j(D_i-D_j)/L=D_i-D$. Because every triple appears in at most
$O(K)$ (Type~A) or $O(K^2)$ (Type~B) switches, each triple's weight
changes by at most $O_\delta(b) + o(1)$, staying strictly positive on
weight-$\ge 1/100$ triples for small $b$. Dividing by $D$ gives a
perfect fractional matching with pair codegrees $O_\delta(1/K)$.
Applying \cref{lem:nibble} with $N=3K$, $h=3$ and $3\tau < \eta$
leaves at most $\eta K$
vertices unmatched per part.

\paragraph{4. Absorption with exact parity.}
Choose $0 < \epsilon, \eta \ll \xi^2$ and $\xi \ll b(\delta)$, and put
$s = \lfloor \xi K\rfloor$. After the adversarial $\le \epsilon K$
edits, pick $4s$ flexible ($X_{ip}$) and $4s$ mandatory ($Y_{ip}$)
vertices uniformly in each of the $6$ part-parity classes $(i, p)$ so
that every test vertex has $\Omega_\delta(\xi^2 K)$ triples into the
other two flexible pools and flexible degrees agree within relative
error $O_\delta(\epsilon) + o(1)$. Indeed, sample independently
across classes, taking disjoint sets within each class. Each flexible
sampling fraction is $(8s/r)(1+O_\delta(\epsilon)+o(1))$. Thus the
expected test degrees are $D(8s/r)^2$ up to the same relative error,
using the original weights after edits. For fixed $\xi$, permutation
concentration within the six classes (exposing their permutations
successively) gives error $o(K)$ simultaneously by the codegree bound.
This choice is existential for each edited instance, so no union bound
over edits is needed. Divide by $D(8s/r)^2$ to obtain weighted
codegrees $O_{\delta,\xi}(1/K)$. Run \cref{lem:nibble} on $X$ with
$N=3K$, $h=3$ and
$3\tau K < s / 100$ (taking $\epsilon$ small enough for $\tau^2$): it
leaves at most $s / 100$ vertices uncovered per part and uses
$2s \pm s/50$ triples of each parity type by~\eqref{eq:parity-counts}.

Apply \cref{lem:hall} (with parameter $2s$, max left degree $\le 40$)
independently in each of the $6$ classes ($|L_{ip}| = 6s$,
$|X_{ip}| = |Y_{ip}| = 4s$). Group the left vertices into $12s$
transversal cells ($3s$ of each parity type). For every cell and every
option $(v_1, v_2, v_3)$ of right neighbours (at most $40^3$ options
per cell), reserve a fresh anchor triple of that parity type together
with three disjoint switches connecting the anchor vertices to
$v_1, v_2, v_3$ (avoiding $X \cup Y$, $\{|v_1|, |v_2|, |v_3|\}$, and
prior reservations; total reserved vertices $O(\xi K) \ll bK$). Each
option runs either in idle mode (anchor phases) or active mode (target
phases plus anchor triple). These reservations are possible greedily
by the type degrees and switch counts in Steps~1 and~2, taking $\xi$
small enough after $b$. The idle modes tile all reserved vertices.
Removing those vertices and $X\cup Y$ therefore leaves equal part
sizes and even combined sum, since each class contributes $8s$ right
vertices. Apply Step~3 to this remainder, leaving $t \le \eta K$ unmatched vertices per part of even
combined sum. Greedily cover each unmatched vertex using two fresh
flexible vertices (supply $\Omega_\delta(\xi^2 K) \gg O(\eta K)$),
spending $a_{ip}$ vertices in class $(i, p)$ with
$a_{i0} + a_{i1} = 2t$ and $a_{11} + a_{21} + a_{31}$ even. Put
$m_{ip} = 2s - a_{ip}$ (part totals $4s - 2t$, combined odd count
even). By~\eqref{eq:parity-counts}, the target type counts for intact
preliminary triples are $s + O(t) < (2s - s/50) - 6t$. Keeping this
number of intact preliminary triples leaves exactly $2s$ uncovered
flexible vertices in every class $(i, p)$, and the six Hall matchings
complete the exact tiling.
\end{proof}

\section{Short unary chains}\label{sec:short}

\begin{theorem}\label{thm:short}
Fix an integer $L \ge 1$ (in particular $L = 8$). Let $(T_i)_{i \ge 1}$
be a sequence of trees of odd order $n = 2K + 1 \to \infty$ having
$k = \Omega(n)$ degree-$2$ vertices, of which only $o(n)$ lie on
maximal consecutive chains of length greater than $L$. Then $T_i$ is
super edge-graceful (with any chosen branch vertex $r$ having sum $0$)
for all sufficiently large $i$.
\end{theorem}

\begin{proof}
Assume that infinitely many trees fail the conclusion, and restrict
to these failures, choosing a failing branch root $r$ in each tree.
Paths are eventually excluded by the hypothesis. Write $g(v)$ for
the incoming edge label, with $g(r)=0$. The unary vertices coincide
with the degree-$2$ vertices. Put
$\sigma = k \bmod 2$. Group the children of every branch into pairs and
at most one triple; the total number of triples has parity
$(2K - k) \bmod 2 = \sigma$. Classify every child group by its
chain-length tuple in $\{0, \dots, L\}^2$ or $\{0, \dots, L\}^3$, or as
\emph{long} if any coordinate has chain length $> L$. Pass to a
subsequence along which the densities of all finitely many bounded
types converge.

If $\sigma=1$, first remove one distinguished triple to an
\emph{exceptional} collection. Add to it all remaining long groups
($o(K)$ groups, $o(K)$ unary vertices), all groups of density-$0$
types, and one group from each positive-density type whose
\emph{remaining} multiplicity is odd. Every remaining type is
\emph{regular}: it has positive limiting density and even multiplicity
$d$. The total exceptional initial edges $a$ and exceptional unary
vertices $s$ satisfy $a = o(K)$, $s = o(K)$, and
$a \equiv s \equiv \sigma \pmod 2$.

Because $k = \Omega(K)$, some regular type (say of multiplicity
$2r_0$, with $r_0 = \Omega(K)$) has a coordinate with chain length at
least $1$. Expose the final unary vertex of each of its $2r_0$ chains
as a \emph{marker} (its child is non-unary).

Partition $I = \{1, \dots, K\}$ uniformly at random (with independent
fair signs) into disjoint blocks:
\begin{itemize}
\item for each regular pair type of multiplicity $d$, a block of size
$d$ (giving opposite random signs to the two initial edges);
\item for each regular triple type of multiplicity $d$, three blocks of
size $d / 2$ (Problem~(i) of \cref{thm:layers} supplies $d / 2$
zero-sum triples, used together with their negatives);
\item for each non-exposed unary level of a regular type of
multiplicity $d$, a resource block of size $d / 2$ (Problem~(ii) pairs
the $d$ signed inputs with resource differences $|x - y|$, using
$y - x$ and $x - y$ on the outgoing edges to swap sums);
\item the remaining pool $W$ of size $r_0 + (a + s) / 2$.
\end{itemize}
For the exposed marker coordinate, let $T \subset \pm I$ be the set of
$2r_0$ signed inputs entering the markers (a single-sign random pool if
the exposed chain has length $1$ in a pair type, and a two-sign pool
otherwise). Fix $r_0$ locations within the block for $W$ before
sampling, giving an initial pool $W_0$. Each triple type uses a signed
zero-sum triple and its negative on two groups in the same coordinate
order. Consequently each coordinate gets both signs of its block.
Each unary exchange level likewise outputs both signs of its entire
resource block. Thus all input sets are specified independently of
the matching decisions. The bounded list of layer requests, including
the final one on the initial marker inputs and $W_0$, has parameters
bounded below by a common $\delta K$ for some $\delta>0$.

Swap one magnitude from each odd-sum regular block with an
opposite-parity element of $W$, keeping signs at their locations.
This costs $O(1)$ edits and is possible with high probability since
each parity occurs linearly often in $W$. Every regular input set and
resource block now has even sum. Apply \cref{thm:layers} to the regular
calls, retaining $T,W$ for the resulting marker inputs and unused pool.

By greedy disjoint extraction and \cref{lem:perm-conc}, with
probability $1 - o(1)$ the pair $(T, W)$ simultaneously enjoys four
properties (each surviving $o(K)$ deletions):
\begin{enumerate}
\item for every $P \in [-K, K] \setminus \{0\}$, there are $\Omega(K)$
choices $b \in T$ of the same sign as $P$ with $|b| \neq |b - P|$ and
$|b - P| \in W$;
\item $\Omega(K)$ disjoint Schur triples $d, e, d + e \in W$ (with
$d \approx 0.1K$, $e \approx 0.2K$, width $K / 100$);
\item $\Omega(K)$ disjoint $3$-marker configurations: positive
$x, x + d, x + d + e \in T$ and $d, e, d + e \in W$ with all six
magnitudes distinct ($x \approx 0.5K$, $d \approx 0.1K$,
$e \approx 0.2K$);
\item $\Omega(K)$ disjoint $4$-marker configurations: positive
$x, x + d, x + d + e, x + e \in T$ and $d, e \in W$ with all six
magnitudes distinct, $d$ odd and $e$ even ($x \approx 0.5K$,
$d \approx 0.1K$, $e \approx 0.2K$).
\end{enumerate}

For the first property, consider the $K-O(1)$ admissible candidate
pairs before sampling. Each magnitude occurs in at most three pairs.
For the other properties, take the free parameters in the indicated
intervals of width $K/100$, with the specified parity restrictions.
For $j=2$ or $3$ parameters this gives $\Omega(K^j)$ candidates and
each magnitude occurs in $O(K^{j-1})$ of them. Hence in every case one
can fix $\Omega(K)$ candidates with pairwise disjoint supports before
sampling. Each succeeds with probability bounded below, and a sign
flip or transposition changes the count of successes by at most two.
Thus \cref{lem:perm-conc} gives exponentially small failure probability,
enough to sum over all $P$. These properties survive the bounded swaps.
Fix a realisation satisfying them and all layer requests.

Embed the exceptional structure greedily using $(T, W)$.
\begin{itemize}
\item If $\sigma = 1$, pick a $3$-marker configuration, assign
$(d, e, -d - e)$ to the outgoing edges of the three markers (cycling
their sums $x, x + d, x + d + e$), and assign $(-d, -e, d + e)$ to the
distinguished triple.
\item Fill each remaining exceptional initial pair with $\pm u$ and
each pair of remaining exceptional triples with $\pm(u,v,-u-v)$,
using fresh magnitudes from $W$. The number of remaining triples is
even. These assignments use $(a-3\sigma)/2$ magnitudes in total.
\item Process the $s$ exceptional unary vertices top-to-bottom: at
input $P$, pick a fresh $b \in T$ with $|b - P| \in W$, place $b - P$
on the unary outgoing edge and $P - b$ on the marker outgoing edge
(swapping their sums; the next input on the chain is $b - P$).
\end{itemize}
Let $S \subseteq T$ and $D \subseteq W$ be the remaining unlabelled
marker inputs and unused resources. Their exact sizes are
$|S| = 2r_0 - 3\sigma - s$ and
$|D| = r_0 + (a + s)/2 - 3\sigma - (a - 3\sigma)/2 - s = |S| / 2$.
If the combined sum parity of $S$ and $D$ is odd, pick a fresh
$4$-marker configuration $(x, x + d, x + d + e, x + e) \in S$ with
$d, e \in D$ ($d$ odd, $e$ even) and place outgoing edges
$(d, e, -d, -e)$ on those four markers: their four vertex sums cycle
$(x + d, x + d + e, x + e, x)$, the removed inputs sum to
$4x + 2d + 2e \equiv 0 \pmod 2$, and the removed resources sum to
$d + e \equiv 1 \pmod 2$, flipping the combined parity to even!

Finally, comparing the updated $(S,D)$ against the initial marker
pool and $W_0$ involves only $o(K)$ edits, since $W$ initially had
just $(a+s)/2$ extra locations. The size relation $|S|=2|D|$ persists.
Apply Problem~(ii) of \cref{thm:layers} to pair $S$ using $D$ exactly,
exchanging sums as before. Every magnitude has been used with both
signs. All non-unary vertices have $H(v)=g(v)$, and the unary sums
permute their incoming labels by disjoint exchanges and cycles.
This gives the required labelling with $H(r)=0$, a contradiction.
\end{proof}

\section{Long unary chains}\label{sec:chains}

As noted in \cref{rem:licence}, this section and \cref{sec:reserve}
adapt Appendices~D.3 and~G of Younso~\citep{You26} under the
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}
licence.

\begin{theorem}\label{thm:chains}
Fix $c > 0$. Root each tree $T$ of odd order $n = 2K + 1$ at a branch
vertex (or at a degree-$2$ vertex if $T$ is a path), and let $u_9$
count the unary vertices belonging to maximal consecutive unary chains
of length at least $9$. Every sufficiently large odd-order tree with
$u_9 \ge c n$ admits a super edge-graceful labelling with root sum $0$.
\end{theorem}

Write $I = [-K, K] \cap \Z$, $I^* = I \setminus \{0\}$, and let $U$ be
the total number of unary vertices. Work by contradiction along a
sequence of counterexamples with $u_9 \ge cn$; constants $O_c(\cdot),
\Omega_c(\cdot)$ depend only on $c$, and $D = D(c) \ge 2$ is a large
fixed integer chosen at the end. Vanishing errors may depend on $D$
and on the positive limiting densities on the chosen subsequence.

\subsection{Gap decomposition and exact sum conservation}

Group the children of every non-unary vertex into pairs and at most one
triple, requiring the first edges of each group to sum to $0$. An arm
with $s$ unary vertices has edges $x_0, \dots, x_s$, unary sums
$x_{i - 1} + x_i$ ($1 \le i \le s$), and \emph{terminal edge} $x_s$
(which supplies the vertex sum at its lower non-unary end-vertex).

On every arm with $s \ge 9$, select $\lfloor (s - 1)/8\rfloor \ge s/16$
\emph{gaps} with boundary edges $(x_i, x_{i + 7})$ for
$i = 1, 9, 17, \dots$. Boundary edges are never first ($i \ge 1$) and
never terminal ($i + 7 \le s - 1$), and are pairwise distinct across
all gaps. Withhold the six interior edges $x_{i + 1}, \dots, x_{i + 6}$
and seven interior sums $x_i + x_{i + 1}, \dots, x_{i + 6} + x_{i + 7}$
of each gap; all other unary sums are called \emph{ordinary}. There are
$m \ge u_9 / 16 \ge cn / 16$ gaps and $U - 7m \ge m$ ordinary sums.
Regard each child group with its two or three arms as a separate
assignment problem. This is possible because its first edges contribute
zero at their common parent. Cut the dependence between the two
boundaries of every $D$-th gap on each arm. A piece starts with a child
group or at the lower boundary of a cut gap. It contains $O(D)$ assigned
edges, every ordinary sum is internal to a piece, and at most $m/D$
gaps are cut.

Once all pieces are labelled without collision, let $P \subset I^*$
($|P| = 6m$) be the unused edge labels, $S \subset I^*$ ($|S| = 7m$)
the unused vertex sums, and $J$ ($|J| = m$) the list of ordered
boundary label pairs $(a, b)$. Because both alphabets $I^*$ and $I$ sum
to $0$, the root supplies $0$, first-edge groups sum to $0$, and every
assigned non-boundary edge label is counted twice in the spent sums
while each boundary label is counted once, we obtain automatically the
exact linear conservation identity
\begin{equation}\label{eq:chain-sum}
  \sum_{s \in S} s
  = 2 \sum_{x \in P} x + \sum_{(a, b) \in J} (a + b).
\end{equation}

\subsection{Comparison kernel and pseudorandom rounding}

Define the symmetric stochastic transition matrix on $I$ by
\[
  Q(a, b) = \frac{\max(|a|, |b|, |a + b|)}{K(K + 1)}\,\ind_{a + b \in I}.
\]
For $a \ge 0$, the numerator sums over $b$ to
$\sum_{z = a}^K z + a^2 + \sum_{z = a + 1}^K z = K(K + 1)$, and
negation handles $a < 0$. With $a$ uniform on $I$, the triple
$(a, b, -a - b)$ is exchangeable, so every edge label and every sum in
a stationary $Q$-walk is marginally uniform on $I$. Moreover,
$Q(a, b) \le 2 / n$ everywhere, and uniformly for all $a, b \in I$,
\begin{equation}\label{eq:Q7}
  \frac{c_*}{n} \le Q^7(a, b) \le \frac{2}{n}
\end{equation}
for an absolute constant $c_* > 0$ (the lower bound comes from six
interior labels with magnitudes in $[0.04n, 0.05n]$, the first and
sixth opposite in sign to $a$ and $b$, making each transition at least
$0.1 / n$).

We use the following rounding consequence of Ehard, Glock and
Joos~\citep[Theorem~1.2]{EGJ20}. Suppose we have $n^{O(1)}$
nonempty rows of size at most $r_0$ (fixed) on $O(n)$ tokens with
weights $w_e \ge 0$, total weight
$\Theta(n)$, maximum token load at most $1 + o(1)$, maximum two-token
load $O(1/n)$, and $n^{O(1)}$ uniformly bounded nonnegative row
tests $f$. Then there exists a matching $M$ satisfying simultaneously
\begin{equation}\label{eq:egj}
  \sum_{e \in M} f(e) = \sum_e w_e f(e) + o(n).
\end{equation}
Indeed, choose an integer $A$ exceeding the row-count exponent by at
least $3$. Replace each row $e$ by $\lfloor n^A w_e\rfloor$ copies and
pad each copy with its own private dummy vertices up to size
$r=r_0+1$. The resulting hypergraph is simple, and a matching selects
at most one copy per original row. Choose a degree upper bound
$\Delta=(1+o(1))n^A$, rounded up. For $\delta=1/(2A)$ the codegrees
are $O(n^{A-1})\le\Delta^{1-\delta}$. The numbers of edges and tests
are polynomial, hence at most $\exp(\Delta^{\xi^2})$ for the fixed
$\xi=\delta/(50r^2)$ of the cited theorem. Each test $1$ or $1+f$
on the copies has total weight $\Omega(n\Delta)$, exceeding its
maximum times $\Delta^{1+\delta}$. Thus the theorem gives its total
divided by $\Delta$ up to relative error $\Delta^{-\xi}$. Subtract
the result for $1$ from that for $1+f$. The error from rounding down
the copy counts is $o(1)$ after division by $\Delta$, proving
\eqref{eq:egj}.

\subsection{Random alphabets and piece matching}

Call terminal edge positions type~$L$ and all other assigned edge
positions type~$A$. Represent each two-child first pair $(u, -u)$ by a
single token, split into three categories $LL, AA, LA$ (counts
$b_{LL}, b_{AA}, b_{LA}$), and let $d_L, d_A$ count the remaining
single positions (including triple first edges). Independently for each
magnitude $j\in\{1,\ldots,K\}$ colour $\{+j,-j\}$ together as a
pair token of category $i$ with probability $b_i/K$ (a fair coin
chooses the terminal sign for $LA$, and either orientation is allowed
for $LL,AA$), two separate singles both of type $L$ or both of type
$A$ with respective probabilities $d_L/(2K)$ and $d_A/(2K)$, or
two members of $P_0$ with probability $p=6m/(2K)$. These probabilities
sum to one by counting edges. A terminal edge supplies its own sum.
Conditional on edge colours, independently for each sign not designated
$L$ (marginal
probability $U / (2K)$), assign it as an ordinary sum token with
probability $(U - 7m) / U$ and into $S_0$ with probability $7m / U$
(marginal probability $q = 7m / (2K)$).

The \emph{common reservoir}
$Z = \{x \in I^* : x, -x \in P_0 \cap S_0\}$ contains each magnitude
independently with probability $p(7m/U)^2=\Omega_c(1)$. We record the
precise supply estimate we use. Consider boundedly many nonconstant
affine integer forms in $b$ variables on a box of side $O(n)$. Suppose
$\Omega(n^b)$ choices meet the prescribed distinctness conditions and
put all forms in $I^*$. Each such choice has probability bounded below
of putting all forms in $Z$, even if some magnitudes coincide. One
magnitude trial affects $O(n^{b-1})$ choices, by solving one affine
equation. Bounded differences therefore gives $\Omega(n^b)$ successful
choices with failure probability $\exp(-\Omega(n))$. This holds
simultaneously for polynomially many tests, including all translates
used below. The same counting bound permits $o(n)$ edits of the pools.
For patterns of absolutely bounded size with an absolute volume lower
bound, the supply is $\Omega_c(n^b)$ and survives $\epsilon(c)n$
edits for sufficiently small $\epsilon(c)>0$.

Fix $D$ and pass to a subsequence on which the densities of the five
edge categories converge. Omit pieces using any category of limiting
density zero, losing $o(n)$ pieces and $o(n)$ assigned positions.
There remain $\Theta_D(n)$ pieces, since there are $2m$ boundary edges
and each piece has bounded size. On each piece draw a comparison
assignment. Take the initial pair $(u,-u)$ with $u$ uniform on $I$, or
the initial triple $(u,v,-u-v)$ with $u$ uniform on $I$ and
$v\sim Q(u,\cdot)$. A cut start is uniform on $I$. Continue along
each arm with conditionally independent $Q$ transitions at ordinary
steps and $Q^7$ transitions across uncut gaps. Each numerical entry
is uniform on $I$, and the boundary law of an uncut gap is
$Q^7(a,b)/n$.

Count the initial opposite pair only once. In the $b$ free coordinates
(one for an initial pair or cut start, two for a triple, one per
subsequent assigned label), the requested numerical forms are
homogeneous and pairwise linearly independent. Indeed the initial forms
are nonparallel, and an ordinary sum involves its new label and its
nonzero predecessor form. Each assignment has probability
$O_D(n^{-b})$. Discard zeros and coincidences of magnitudes, losing
$O_D(1/n)$ mass. With a prescribed nonzero pin the discarded mass is
$O_D(n^{-2})$, since a collision equation either conflicts with the pin
or is independent of it.

A compatible assignment is a row requesting its piece token, edge
tokens and ordinary sum tokens. Give it its comparison probability
divided by the product of the numerical token probabilities. The
divisors are $b_i/K$ for a same-type pair, $b_{LA}/(2K)$ for a
specified mixed orientation, $d_i/(2K)$ for a single and
$(U-7m)/(2K)$ for an ordinary sum. Each is bounded below along this
subsequence. Distinct magnitudes have independent trials. Thus the
expected piece load is $1+o(1)$. For a numerical token condition on
the trial at its magnitude. The other divisors cancel in expectation.
A specified signed value at a single, ordinary sum or mixed pair has
probability $1/n$, and an unsigned pair has probability $2/n$.
Summing over its possible positions and dividing by its own probability
bounds the conditional expected load by $2K/n$.

Changing a trial affects $O(1/n)$ weight at a piece. At a pinned
numerical token, changing a different trial affects $O(n^{-2})$ per
piece, by linear independence of every two request forms. Bounded differences at tolerance $n^{-1/4}$ therefore gives
piece loads $1+o(1)$ and numerical loads at most $1+o(1)$
simultaneously. The same one- and two-pin counts give two-token
loads $O(1/n)$ deterministically. Constants here may depend on $D$
and the limiting densities.

For any gap boundary pair $(a, b)$, let
\[
  B_{ab}(x_1, \dots, x_6)
  = \frac{Q(a, x_1) Q(x_1, x_2) \cdots Q(x_6, b)}{Q^7(a, b)}
\]
be the $7$-step bridge law on its $13$ slots (six interiors
$x_1, \dots, x_6$ and seven sums). Set
$F_{jv}(a,b)=n\Prb_{B_{ab}}(\text{slot }j=v)$ for $v\in I^*$.
A pin leaves at most $n^5$ choices, each of bridge probability
$O(n^{-6})$ by~\eqref{eq:Q7}, so $F_{jv}=O(1)$. Its mean under the
comparison boundary law is one by stationarity and exchangeability.
Define
$G_{jv}(a, b) = F_{jv}(a, b)$ multiplied by $\ind_{S_0}(a + v) / q$ if
$j = x_1$, $\ind_{P_0}(v - a) / p$ if $j = a + x_1$,
$\ind_{S_0}(b + v) / q$ if $j = x_6$, $\ind_{P_0}(v - b) / p$ if
$j = x_6 + b$, and $1$ for the other nine slots (indicators vanish off
$I^*$).

For each $j,v$ test the sum of $G_{jv}(a,b)$ over uncut gaps in a
piece. Also test the number of uncut \emph{central} pairs, meaning
$(a,b)\in[-0.02n,0.02n]^2$. These tests are bounded for fixed $D$.
For a modified factor the additional membership test cancels its
divisor in expectation unless the requested value is zero or shares a
magnitude with a numerical request of the piece. Values outside $I$
have $F_{jv}=0$. The exceptions cost $O_D(1/n)$ in comparison mass
because the new form has nonzero constant term $\pm v$ whereas the
piece forms are homogeneous. Changing one trial affects $O(1/n)$
weighted test mass per piece, since the extra test can change only
for a bounded number of endpoint values. Thus the same bounded
differences argument applies to the total weighted tests divided by
$n$, before choosing the matching. The comparison probability of a
central pair is bounded below absolutely by~\eqref{eq:Q7}.

Fix colours meeting all these estimates and with each category count
within $o(n)$ of its mean. Apply~\eqref{eq:egj} to the tests above
and the constant test. The total weight is the number of retained
pieces up to $o(n)$, so all but $o(n)$ pieces are matched. Fill every
omitted or unmatched piece greedily using $Z$, avoiding magnitudes
used in earlier repairs. Take its free variables in
$[-0.06n,0.06n]$. The third initial label has magnitude at most
$0.12n$ and every ordinary sum has magnitude at most $0.18n$.
The excluded hyperplanes cost $O_D(n^{b-1})$ choices, so the supply
estimate applies. Both signs of every magnitude in $Z$ were available
as edges and sums. By the category counts and the $o(n)$ repairs,
$P,S$ differ from $P_0,S_0$ by $o(n)$ elements. All boundary labels
are distinct and outside $P$. Since $D\ge2$, the central test gives
$\Omega_c(n)$ central pairs in $J$. Uniformly in $j,v$ we have
\begin{equation}\label{eq:G-bound}
  \sum_{(a, b) \in J} G_{jv}(a, b) = m + O_c(n / D) + o(n),
\end{equation}
where the $O_c(n / D)$ error arises solely from the at most $m / D$ cut
gaps with constant independent of $D$.

\subsection{Initial fractional weights, exchanges and inverse estimate}

A \emph{legal gap row} consists of $(a,b)\in J$, six distinct
interiors $x_1,\ldots,x_6\in P$ and seven distinct sums in $S$.
Treat different orderings as different rows. The parts $P$ and $S$
have separate tokens even for equal signed values. Give each row weight
$w_R = B_{ab}(x) p^{-6} q^{-7} = O_c(n^{-6})$. Call a row \emph{thick}
if every transition $(x_i, x_{i + 1})$ has at least one end-vertex of
magnitude at least $0.001n$; every thick row satisfies
$w_R = \Omega_c(n^{-6})$. Every single token lies in $O(n^6)$ rows, and
every pair of distinct tokens lies in $O(n^5)$ rows (even a dependent
pair $(x_1, a + x_1)$ fixes $a$, hence a unique pair in $J$, leaving
five coordinates).

We claim that every token $\tau$ satisfies
\begin{equation}\label{eq:loads}
  \sum_{R\ni\tau}w_R=1+O_c(1/D)+o(1).
\end{equation}
First perform simultaneous tests on $P_0,S_0$ for \emph{all} distinct
nonzero $a,b$, since the eventual boundary list may depend on these
pools. For a boundary pair use all six free coordinates.
For a numerical pin at slot $j$ with value $v\ne0$, multiply the
contribution from this pair and slot by $n$, leaving five free
coordinates. Omit the membership indicator and divisor of the pin and
also of the forced partner, if any, at the corresponding end. If that
partner is outside $I^*$ the actual contribution is zero.

For the unpinned test the thirteen affine forms are nonconstant and
no two agree identically up to sign. For the pinned test, the only
slots forcing a partner are the two end interiors and the two end
sums. Among the remaining free forms an identity up to sign requires
$a=\pm v$ or $b=\pm v$. Indeed pinning an interior replaces the
neighbouring sums by singletons with offset $v$, and pinning an end
sum fixes its adjacent interior to a nonzero constant whenever the row
is possible. For a pinned internal sum substitute $z,v-z$ for its
two labels. These two forms are distinct up to sign since $v\ne0$.
The adjacent outer sums have different supports, with a possible
coincidence on the singleton support only at an end. For fixed $v$
at most four pairs of $J$ are exceptional, each contributing
$O_c(1/n)$ before the factor $n$.

All other zero and magnitude exclusions cost $O(n^5)$ choices without
a pin and $O(n^4)$ with one. On the remaining choices the free tests
cancel their divisors in expectation, by independence across
magnitudes. Thus the expected tested quantities are $1+O_c(1/n)$
and $F_{jv}(a,b)+O_c(1/n)$, respectively. Changing one magnitude
trial changes either quantity by $O_c(1/n)$, since every tested form
is nonconstant. Bounded differences gives errors $o(1)$ uniformly
over the polynomially many tests. The bounds survive the $o(n)$
edits of the pools on all free tests.

For a pin present in the final pool restore its divisor and the exact
indicator and divisor of its forced partner. This requires no
independence between those two entries. A changed partner indicator
affects only boundedly many pairs for fixed $v$ by distinctness of the
endpoints. Hence the load from a single numerical slot is
\[
  \frac{1}{n p_j}\sum_{(a,b)\in J}G_{jv}(a,b)+o(1),
  \qquad
  p_j=\begin{cases}p&\text{for interiors},\\q&\text{for sums}.\end{cases}
\]
By~\eqref{eq:G-bound}, summing over the six or seven slots proves
\eqref{eq:loads}, since $6m/p=7m/q=2K$.

Equip the three token parts $(J, P, S)$ (row multiplicities $(1, 6, 7)$)
with integer values $(a + b,\ 2x,\ -s)$ in $[-n, n]$; every legal row
has total value $0$, and the full inventory has total value $0$
by~\eqref{eq:chain-sum}. We verify the four hypotheses of the Additive
Reserve Lemma (\cref{lem:reserve} in \cref{sec:reserve}):

\paragraph{Hypotheses 1--3 (disjoint supplies and integer switches).}
For $D$ sufficiently large, \eqref{eq:loads} and the row weight bound
give $\Omega_c(n^6)$ rows per token. Greedily selecting disjoint
companions rules out only $O(n^5)$ further rows per choice, by the
pair count. Likewise, among $\Omega_c(n^7)$ whole rows each choice
rules out only $O(n^6)$. This proves Hypothesis~1.
Hypothesis~2 on the designated part $S$ follows from
two-translate supplies in $Z$ ($\Omega_c(n)$ disjoint pairs $(s + h, s)$
for all $1 \le h \le n / 100$).

For Hypothesis~3 use the following exchanges on thick rows.
Require every freely chosen interior or sum to lie in $Z$ and
in its final part. The supply estimate applies after discarding
accidental equalities within each part. In particular we may avoid
any sufficiently small $\epsilon(c)n$ forbidden tokens, including
previous allocations, except where an exchange explicitly reuses
a token. Central boundary pairs are chosen separately from $J$.
\begin{itemize}
\item \emph{Basic sum exchange.} For four distinct $t, t + h, r, r + h
\in S$ with $0 < |h| \le 0.02n$ and $|r| \le 0.04n$, choose a central
pair $(A, B) \in J$, put $a = t - x$ and $b = r - x$, and compare the
two thick rows
\[
  (a, x, z, x + h, b, y)
  \longleftrightarrow
  (a, x + h, z, x, b, y)
\]
with $|x-t/2|\le0.04n$ and $|y|,|z|\in[0.04n,0.05n]$.
Discard choices in which any of $x,x+h,a,b$ has magnitude below
$0.001n$, losing at most $0.008n+O(1)$ values of $x$. The four
magnitudes are at most $0.34n$, so all sums are in range.
The two orders have identical interiors and common sums
$A+a,x+z,x+h+z,b+y,y+B$. Their other sums change from
$\{t,r+h\}$ to $\{t+h,r\}$. All free forms are nonconstant and
distinct as expressions within each part since $h\ne0$ and $t\ne r$.
We obtain $\Omega_c(n^3)$ choices per central pair, hence
$\Omega_c(n^4)$ thick choices overall.

\item \emph{General sum exchange.} Take two disjoint sets of sum
tokens of equal size at most $5\cdot10^8$ and equal sum. Pair them
arbitrarily. For a displacement $|d|>0.01n$ use
$q=\lceil |d|/(0.0095n)\rceil\le110$ equal steps, perturbing each
intermediate point by at most $0.0002n$ onto a fresh sum token.
The interval supply gives such tokens and all steps have nonzero
magnitude at most $0.01n$. Order the increments $h_i$ by taking a
sign opposite to the current partial sum whenever it is nonzero.
The partial sums $p_i$ begin and end at zero and have magnitude at
most $0.01n$.

For each nonzero $p_i$ choose a fresh central pair of sum tokens
$c_i,c_i+p_i$. Use it in the negative direction at step $i$ and the
positive direction at step $i+1$. Step $i$ now has changes
$h_i,p_{i-1},-p_i$ with zero changes omitted. Their sum is zero.
Take a fresh cycle of two or three sum tokens whose successive
displacements are the negatives of these changes in order. Its
first token can be chosen within $0.01n$ of zero by the translate
supply, so all lie in $[-0.03n,0.03n]$. No proper nonempty sublist
sums to zero, so its vertices are distinct. Couple each change to
its opposite on this cycle by one basic sum exchange. Every cycle
token, bridge token and intermediate subdivision token is used
once per state, irrespective of the ordering of the increments.
\item \emph{Pair and interior exchanges.} Compare $(A, B) \in J$ with a
fresh central $(A_0, B_0)$ via shared interiors of magnitudes in
$[0.04n, 0.05n]$ ($\sgn(x_1) = -\sgn(A)$, $\sgn(x_6) = -\sgn(B)$;
$\Omega_c(n^6)$ choices), chaining twice through $(A_0, B_0)$.
For fixed boundary pairs, the four changed end sums and five
shared sums are distinct as affine expressions, because the
endpoints are distinct. Similarly compare $x\in P$ with a fresh
central $x_0\in P\cap[-0.02n,0.02n]$ in position~$3$. Use a fresh
central boundary pair and five other interiors of magnitudes in
$[0.04n,0.05n]$ with $\sgn(x_2)=\sgn(x_4)=-\sgn(x)$. The two rows
are thick and in range. Their four changed and five common sums
are distinct as expressions since $x\ne x_0$. This gives
$\Omega_c(n^6)$ choices including the boundary pair, even for
prescribed distinct $x,x_0$. Again chain two such comparisons
through a fresh central token to effect an arbitrary replacement.
The middle token is used once in each state.
\end{itemize}
Given two disjoint token sets $T_0, T_1$ of size at most $10^8$ with
equal part counts and equal total value, match their $J$- and $P$-parts
via pair and interior exchanges (producing at most $4 \cdot 10^8$
private changed sum tokens $L_0,L_1$ per side). To use all private
tokens once, exchange $(T_0\cap S)\cup L_1$ against
$(T_1\cap S)\cup L_0$. These sets have equal counts and ordinary
sums by the value condition and the zero value of every legal row.
Each side has at most $5\cdot10^8$ tokens. There are at most $110$
steps per change and three basic comparisons per step. Even allowing
$40$ tokens per comparison including auxiliary ports, plus two
comparisons per original pair or interior, the total internal cost
is below $10^{15}$. This proves Hypothesis~3.

\paragraph{Hypothesis 4 (exact fractional matching after balanced
deletion).}
Delete any balanced subinventory of at most $\epsilon n$ tokens,
retaining the names $J,P,S$ for the surviving parts. All the thick
comparison supplies persist for sufficiently small $\epsilon(c)$.
Let $M_*$ be the surviving token-by-thick-row incidence matrix and for any
vector $y = (A, B, C)$ on $(J, P, S)$ set $L = \|M_*^{\mathsf T} y\|_1$.
Observe that the $3$-dimensional kernel space
\begin{equation}\label{eq:kernel}
  A(a, b) = \alpha(a + b) - 6\gamma - 7\beta,
  \quad
  B(x) = 2\alpha x + \gamma,
  \quad
  C(s) = -\alpha s + \beta
\end{equation}
satisfies $M_*^{\mathsf T} y = 0$. We claim that the $\ell^1$-distance
of $y$ to this kernel space is $O_c(L / n^6)$:
\begin{enumerate}
\item \emph{Estimating $C$:} Put $T = \lfloor 0.01 n\rfloor$,
$S_h = \{t : t, t + h \in S\}$, $V_h = S_h \cap [-0.02n, 0.02n]$, and
$\partial_h(t) = C(t + h) - C(t)$. Every ordered thick row enters a
basic sum exchange in at most $2$ ways (determining $(t, r, h)$ from
$(s_2, s_5, x_2, x_4)$), so summing over all basic sum exchanges (using
a third point in $V_h$ to bypass the at most $3$ colliding partners)
gives $\sum_{h = 1}^T \sum_{t \in S_h, r \in V_h} |\partial_h(t) -
\partial_h(r)| = O_c(L / n^4)$. Setting $g(h) = \avg_{V_h} \partial_h$
($g(0) = 0$) gives $E := \sum_{h = 1}^T \sum_{t \in S_h} |\partial_h(t)
- g(h)| = O_c(L / n^5)$. Telescoping over the $\Omega_c(n)$ triples
$(s, s + h, s + h + k)$ in $S$ yields
$E' := \sum_{h, k \ge 0,\, h + k \le T} |g(h + k) - g(h) - g(k)| =
O_c(E)$. Pick $R \in [T/3, T/2]$ with
$\sum_{0 \le x < R} |g(R + x) - g(R) - g(x)| \le 10 E' / T$, and put
$u(x)=g(x)-xg(R)/R$ on $\Z/R\Z$ with representatives $0\le x<R$.
Its total absolute additive error is at most $11E'$. Indeed, for
$x+y\ge R$ split the error at $x+y=R+z$. The additional error
$|g(R+z)-g(R)-g(z)|$ occurs at most $R$ times for each $z$.
Averaging in the second variable gives $\sum_x|u(x)|\le11E'/R$,
since $\sum_y(u(x+y)-u(x)-u(y))=-R u(x)$. Thus
$f(s)=C(s)-s g(R)/R$ satisfies
\[
  \sum_{s,t\in S,\,0<t-s<R}|f(s)-f(t)|
    \le E+n\sum_x|u(x)|=O_c(E).
\]
Partition $I$ as equally as possible into $1000$ consecutive cells,
each holding $\Omega_c(n)$ points of $S$. Two adjacent cells together
have diameter below $R$. Averaging within cells and comparing
successive means gives, for the first cell's mean $\beta$ and
$\alpha=-g(R)/R$,
$\|C - (-\alpha s + \beta)\|_1 = O_c(E / n) = O_c(L / n^6)$.
\item \emph{Estimating $B$ and $A$:} Subtract~\eqref{eq:kernel} at
$(\alpha, \beta, 0)$ and discard $C$ (preserving $O_c(L)$ row score).
Each interior exchange between $x \in P$ and $x' \in P \cap [-0.02n,
0.02n]$ has $\Omega_c(n^6)$ thick pairs with row multiplicity $O(n)$,
yielding $\gamma = \avg_{P_{\mathrm{cent}}} B$ with
$\|B - \gamma\|_1 = O_c(L / n^6)$. Subtracting $(-6\gamma, \gamma, 0)$
and discarding $B$, each $(a, b) \in J$ lies in $\Omega_c(n^6)$ thick
rows, giving $\|A\|_1 = O_c(L / n^6)$.
\end{enumerate}

Let $M$ include all surviving legal rows and let $w$ be their original
weights. Extend corrections on thick rows by zero elsewhere. Put
$r=\mathbf{1}-Mw$ on the surviving tokens.
Because the deleted inventory is balanced, $r$ annihilates the kernel
space~\eqref{eq:kernel}; by~\eqref{eq:loads},
$\|r\|_\infty \le O_c(1 / D + \epsilon) + o(1)$. Hence for every $y$,
$|\langle y, r\rangle| \le (O_c(1/D + \epsilon) + o(1)) n^{-6}
\|M_*^{\mathsf T} y\|_1$. By linear-programming duality, $r = M_* z$
for some correction vector $z$ on thick rows with
$\|z\|_\infty \le (O_c(1/D + \epsilon) + o(1)) n^{-6}$. Choosing $D(c)$
sufficiently large, then $\epsilon(c)$ sufficiently small, then $n$
large ensures $\|z\|_\infty$ is below half the thick-row lower bound
$\Omega_c(n^{-6})$, yielding an exact nonnegative fractional matching
$w + z$ with pair weights $O_c(1/n)$.

Finally, pick $F = F(c) \ge 10^{1000}$ large enough to dominate all
constants in Hypotheses~1--4 with $1 / F < \epsilon$; once
$n \ge F^{10^9}$, \cref{lem:reserve} tiles all $m$ gaps exactly,
completing the proof of \cref{thm:chains}. \qed

\section{The additive reserve lemma}\label{sec:reserve}

Let $F \ge 10^{1000}$ and $n \ge F^{10^9}$ be integers. Suppose we are
given at most $10n$ tokens partitioned into fixed parts, each carrying
an integer value in $[-4n, 4n]$, and a family of \emph{legal rows},
each using $k \le 14$ distinct tokens with prescribed positive
multiplicities across all parts and total value $0$. Call a subinventory
\emph{balanced} if its part counts are a nonnegative integer multiple
of the row multiplicities and its total value is $0$.

\begin{lemma}[Additive reserve lemma]\label{lem:reserve}
A balanced inventory tiles into disjoint legal rows whenever the
following four hypotheses hold:
\begin{enumerate}
\item Each token has at least $n / F$ pairwise disjoint companion sets
completing it to a legal row, and at least $n / F$ disjoint whole legal
rows exist.
\item In one designated part, for every integer $1 \le h \le n / 100$
there exist at least $n / F$ disjoint pairs of tokens with value
difference $h$.
\item For any two disjoint token sets of size at most $10^8$ having
equal part counts and equal total value, and any forbidden set of at
most $n / F$ other tokens, there is a \emph{switch} using at most
$10^{15}$ fresh internal tokens that tiles together with either
terminal set.
\item After deleting any balanced subinventory of at most $n / F$
tokens, the complement admits a perfect fractional matching with pair
weights at most $F / n$.
\end{enumerate}
\end{lemma}

\subsection{Multi-alternative switching and bounded-degree junctions}

Assume fewer than $n / (10F)$ tokens have been allocated so far. Given
a list $Y_1, \dots, Y_p$ ($1 \le p \le 2^{161}$) of alternative sets of
size at most $10^6$ having identical part counts and value sums
(possibly intersecting), choose fresh disjoint companions for $Y_1$ and
let $Z$ be their union, so each $Y_i \cup Z$ has the inventory of
$|Y_1|$ whole rows. For each $i$, pick a fresh collection $W_i$ of
$|Y_1|$ disjoint whole rows and install a switch (Hypothesis~3) between
$Y_i \cup Z$ and $W_i$. Selecting alternative $i$ uses the $Y_i \cup Z$
side of switch $i$ (tiling $W_i$ separately) and the $W_j$ side of
every other switch $j \neq i$, at internal cost at most
$10^{16}(p+1)$ tokens. Indeed, $\lvert Y_i\cup Z\rvert\le
14\cdot10^6<10^8$. At each choice exclude all alternatives and all
previously allocated objects except the intended terminals. The
allocation bound leaves room under Hypothesis~3, and each excluded
token spoils at most one member of any fixed disjoint supply list.

An \emph{oriented wire} of weight $1 \le h \le n / 100$ consists of two
fresh tokens $(u, u + h)$ in the designated part (Hypothesis~2): a bit
$b \in \{0, 1\}$ assigns $u + bh$ to the head and the other token to
the tail, changing the head's value by $+bh$ and the tail's by $-bh$
relative to $b=0$. Implement any required list of allowed bit patterns
by a \emph{local program} as above, provided the alternatives have
the same part counts and total value. A program may include a choice
of one external token when its value is included in this calculation.
Allocate the wires before installing programs. Consistent endpoint
choices consume each wire token exactly once. A \emph{signed wire}
with states $-1,0,1$ consists of opposite oriented wires with signal
equal to the difference of their bits.

To build a freely balancing \emph{junction} on $m$ terminals of common
weight $h$, place the $m$ terminals on $m$ vertices and form the
multigraph of $40$ independent uniform permutations on the $m$ vertices
(dropping loops). The probability that some set of size
$1 \le i \le m / 2$ has fewer than $i$ crossing edges (hence at least
$39i$ images staying inside) is at most
\[
  \sum_{1 \le i \le m/2} \binom{m}{i} \binom{40i}{i}
  \Bigl(\frac{i}{m}\Bigr)^{39i}
  \le \sum_{i \ge 1} \bigl(40 e^2 \, 2^{-38}\bigr)^i < 1.
\]
Placing one wire in each direction on every edge (at most $161$ wires
and $2^{161}$ patterns per vertex) and enforcing flow conservation at
every vertex by local programs routes any zero-sum integral imbalance
in $\{-1,0,1\}^m$ by the integral max-flow min-cut theorem. Indeed
the imbalance across each cut is bounded by the smaller side. Use
a separate terminal for each oriented constituent of a signed wire,
so the $161$ bound counts individual bits.

\subsection{Linear-cost displacement summation network}

Given $M \le 10n$ prescribed displacements $c_i \in [-8n, 8n]$ with
input bits $b_i \in \{0, 1\}$, we build a fixed network that extends
every assignment satisfying $\sum c_i b_i = 0$. Let $d$ be the largest
odd integer at most $(n / 100)^{1/3}$ (so $n / 110 < d^3 \le n / 100$).
Expand each $|c_i|$ into three base-$d$ digits ($u \in \{1, d, d^2\}$,
one wire of weight $ju$ for each nonzero digit $j$) plus a multiple of
$d^3$ (one wire of weight $d^3$ per unit of quotient); each source uses
at most $1000$ wires, oriented away if $c_i>0$ and towards the source
if $c_i<0$. Set every bit in this bundle to $b_i$. Its contribution
to the change at the source is $-c_i b_i$.

Process places $u = 1, d, d^2$ in order. At place $u$, group incoming
terminals by digit $1 \le j < d$ (carries from the preceding place
enter at $j = 1$). At each doubling level, if the absolute signed
multiplicity bound at digit $j$ is $C_j > 0$, output one signed
remainder wire of weight $ju$ and $\lfloor C_j / 2\rfloor$ doubled
outlets (each feeding two equal signed weight-$ju$ wires to an
auxiliary node emitting one wire of weight $(2j \bmod d)u$ and, if
$2j \ge d$, a carry wire of weight $du$, valid since
$2j=(2j\bmod d)+d\lfloor2j/d\rfloor$). Require the two inputs and
all outputs of that auxiliary vertex to have the same signed signal.
An incoming signed multiplicity $a$ with $|a|\le C_j$ is routable by
activating $\lfloor |a|/2\rfloor$ outlets with its sign and taking the
signed remainder. The remaining outlets are zero. Since $d$ is odd,
$j\mapsto 2j\bmod d$ permutes $\{1,\ldots,d-1\}$, so the next
capacities are $\lfloor C_j/2\rfloor$ at the corresponding digits.
They eventually vanish and their total over all levels is at most
twice the initial sum. Split each signed remainder of digit $j$ into
$j$ equal signed
unit wires of weight $u$ via a chain $j = (j - 1) + 1$, feeding a
common weight-$u$ junction of total input count $D$. Because all
unprocessed signals are multiples of $du$ and $\sum c_i b_i = 0$, the
net imbalance at this junction is divisible by $d$; providing
$\lfloor D / d\rfloor$ outgoing signed carry wires of weight $du$ (each
split back into $d$ equal unit wires at the junction) balances it
completely. After place $d^2$, one balancing junction of weight $d^3$
closes the network.

At each place with initial capacity $C$, at most $C$ ordinary carries
and $D / d$ final carries occur, where
$D\le d^2(1+\log_2(2+C))$, by counting at most $d$ remainders
per level and at most $d$ units per remainder. The next initial
capacity is at most $1000M+2C+2D/d$, counting both constituents
of each signed carry. Iterating three times from at most $1000M$
gives $C\le10^5 M+n^{0.75}$ and $D\le n^{0.75}$ at every place,
using $1+\log_2(2+10^6 n)<n^{0.05}$. Each unit of capacity or
chain length needs fewer than $100$ wires and vertices before
expanding the junctions. Each junction terminal adds a vertex and
at most $160$ incident wires. Thus fewer than
$10^{15} (M + n^{0.8})$ wires and auxiliary vertices are used, each
non-source local program consuming at most $161$ tokens with at most
$2^{161}$ alternatives.

\subsection{Building the reserve and finite Poisson rounding}

Set $U = F^{1000}$, $\epsilon = U^{-4}$, and
$\ell = \lfloor U^{-64} n\rfloor$. Independently mark each token into
disjoint sets $Q, R$ with probabilities $\epsilon, 3\epsilon$. By
Chernoff bounds over the at most $10n + 30$ size and companion-list
tests (each disjoint list has mean at least $(n / F)\epsilon^{14} \ge
U^{-57} n$), fix an outcome such that in every part $|R| \ge 2|Q|$,
$|Q| \ge U^{-6} n$, total marked count is at most $60 \epsilon n$, and
at least $U^{-60} n$ entries of every companion list (and at least
$U^{-60} n$ disjoint whole rows) lie wholly inside $Q$.

In each part of row multiplicity $r$, create $s = |Q| + |R| - r\ell$
left slots and construct a bipartite graph of maximum degree at most
$120$ between these slots and $Q \sqcup R$ that admits a perfect
matching after deleting any $r\ell$ tokens from $Q$: take $40$
independent uniform injections from the left into a doubled copy of $R$
and $40$ from the right into a doubled copy of the left, and project
back. Since $r\ell < |Q| / 2$, both target sizes before doubling are at
least $2s / 3$, and the probability that either side fails to expand on
sets of size $2 \le i \le \lceil s / 2\rceil$ is at most
\[
  2 \sum_{i = 2}^{\lceil s / 2\rceil}
  \biggl[\Bigl(\frac{2es}{i}\Bigr)^2
    \Bigl(\frac{3i}{2s}\Bigr)^{40}\biggr]^i < 1,
\]
where the bracket increases with $i/s$ and is below $0.01$ at
$i/s=0.501$. Singletons expand automatically. On the left the
expansion uses only $R$, so persists after every allowed deletion.
A deficient left set of size $i>\lceil s/2\rceil$ would leave at
least $s-i+1$ surviving right vertices with at most $s-i$ neighbours
between them, contradicting right expansion. Hall's theorem therefore
gives the required matchings.

Fix $\ell$ disjoint whole rows inside $Q$ as a reference deletion and
fix the resulting perfect matchings. At each left slot with reference
value $v_0$, its at most $120$ candidate tokens of values $v$ define
displacements $c_i = v - v_0$ ($M \le 7200 \epsilon n$ total
displacements). Connect all slots to the summation network above and
install local slot programs. For each option consume its candidate
token and the slot ends of every incident wire, setting its own
bundle to one and all other bundles to zero. The change $v-v_0$
is cancelled by the chosen bundle, so the part counts and total
value are fixed. Each alternative uses at most $1+120\cdot1000$
tokens. The total number of allocated tokens (including all
marked tokens, wires, keys, private rows and switches) is at most
$10^{100}(7200 \epsilon n + n^{0.8}) < n / (10F)$, so all allocations
succeed. Denote this reserve inventory by $W$ (which is balanced, as
seen from the reference deletion); whenever any balanced subinventory
of $\ell$ row-equivalents is deleted from $Q$, the Hall matchings
produce zero total displacement and the network tiles the remainder of
$W$.

By Hypothesis~4, the complement of $W$ admits a perfect fractional
matching with pair weights at most $F / n \le U / n$. To round it
without asymptotic input, set $t = U^{-70} / 100$ and
$R_0 = \lceil 70 \ln U / t\rceil \le U^{71}$. In each of $R_0$ rounds,
pad token loads to $1$ with dummy singletons, draw independent
$\operatorname{Poisson}(t w_e)$ arrivals, retain each real row with
exactly one arrival and no intersecting arrival, delete all touched
tokens, multiply surviving real weights by $e^{(k - 1)t}$, trim each
row by dividing by the product of $\max(1, \text{pre-trim load})$ over
its tokens, and drop dummy rows. The pre-trim load counts only the
surviving real rows after growth. Throughout, real pair weights remain
below $\lambda=U^{-1088}$ (since $U e^{13R_0t}/n\le U^{912}/n$
and $n\ge U^{2000}$).

Fix a round and a token $v$, conditional on the history and on $v$
surviving. The counts for rows avoiding $v$ remain independent with
unchanged laws. The total weight of such rows meeting a fixed row
through $v$ is at least $k-1-\binom{k}{2}\lambda$, by the padded
unit loads and subtraction of pair overlaps. Consequently the expected
grown load $X_v$ before trimming is at most $e^{100t\lambda}$.
For a row $f$ avoiding $v$, changing its arrival indicator changes
$X_v$ by at most
\[
  c_f=2\sum_{u\in f} p_{vu}\le28\lambda,
  \qquad p_{vu}=\sum_{e\supseteq\{v,u\}}w_e.
\]
Here the growth factor is less than $2$. Moreover
$\sum_f t w_f c_f\le 2t\sum_{u\ne v}p_{vu}\le28t$ by unit loads.
The independent-coordinate variance bound, applied to the arrival
indicators of probabilities at most $tw_f$, gives
$\operatorname{Var}(X_v)\le\sum_f tw_f c_f^2\le784t\lambda$.
Thus $\E[(X_v-1)_+]\le e^{100t\lambda}-1+\sqrt{784t\lambda}
\le10^3\sqrt{\lambda}$.

Trimming restores loads at most one. Its total mass loss is at most
the sum of the positive overloads by
$1-\prod_i a_i\le\sum_i(1-a_i)$ for $0\le a_i\le1$. Write $A_i$
for surviving real weight after round $i$ and $G_i$ for the number
of rows kept in that round. The total padded weight intersecting any
row is at most $k$, so conditional on the history,
\[
  \E[G_i]\ge te^{-kt}A_{i-1},\qquad
  \E[A_i]\ge e^{-t} A_{i-1}-10^4 n\sqrt{\lambda}.
\]
Indeed one isolated arrival has probability at least $tw_e e^{-kt}$,
and survival with growth gives expected weight at least
$w_e e^{-kt}e^{(k-1)t}$. Iterating and summing, we obtain
\[
  \E\sum_{i=1}^{R_0}G_i\ge
  \frac{te^{-kt}(1-e^{-R_0t})}{1-e^{-t}}A_0
  -10^4 R_0^2 n\sqrt{\lambda}.
\]
The coefficient of $A_0$ is at least $1-2U^{-70}$ since
$e^{-R_0t}\le U^{-70}$ and $kt\le14U^{-70}/100$. Multiplying
the expected shortfall by $k$, and using $kA_0\le10n$ and
$R_0\le U^{71}$, gives fewer than $U^{-68}n$ uncovered tokens in
expectation. Fix such an outcome.

Match each uncovered token with a fresh disjoint companion set in $Q$.
The uncovered inventory is balanced, being a balanced complement
minus whole rows. Hence the union $D_Q$ of used $Q$-tokens is balanced
by subtracting that uncovered inventory from the new rows. It has
multiplicity at most $14 U^{-68}n<\ell$. Augment $D_Q$ with additional
disjoint whole
rows in $Q$ to reach multiplicity $\ell$ (spending fewer than $20\ell
< U^{-60} n$ tokens of $Q$). Tiling $W \setminus D_Q$ via the reserve
completes the proof of \cref{lem:reserve}. \qed

\begingroup
\setlength{\bibsep}{0pt}
\Needspace{22\baselineskip}

\endgroup

\end{document}